\documentclass[12pt,oneside,openany]{book}
\usepackage[paperwidth=5.2in,paperheight=7.6in,margin=.67in,top=.81in,bottom=.76in,headheight=16pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz,fancyhdr}
\definecolor{navy}{HTML}{16334D}
\definecolor{sea}{HTML}{006B68}
\definecolor{rust}{HTML}{AC4225}
\usepackage[colorlinks,allcolors=sea,hypertexnames=false,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Quasilinear-Time Exact Sampling on Integer Fibers},pdfauthor={Ayu Tukimiya}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -1ex minus -.2ex}{1.8ex plus .2ex}{\normalfont\large\bfseries\color{navy}\raggedright}}
\makeatother
\newcommand{\N}{\mathbb Z_{\ge0}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\soft}{\widetilde O}
\newcommand{\bits}{\operatorname{bits}}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\ch}[3]{\chapter[#1]{#2}\label{#3}}
\newcommand{\see}[1]{Chapter~\ref{#1}}
\newcommand{\topic}[1]{\section{#1}}
\newcommand{\lead}[1]{\par\medskip\noindent{\bfseries\color{sea}#1.}\enspace}
\newcommand{\result}[2]{\par\medskip\noindent{\bfseries\color{navy}Theorem #1\quad #2.}\enspace}
\newtheorem{lemma}{Lemma}[chapter]
\newtheorem{prop}[lemma]{Proposition}

\newcommand{\panel}[3]{\par\medskip\noindent\begin{minipage}{\linewidth}\centering\small #2\par\medskip\raggedright\refstepcounter{#1}\textbf{\color{sea}\csname #1name\endcsname~\csname the#1\endcsname.} #3\end{minipage}\par\medskip}
\newcommand{\fig}{\panel{figure}}\newcommand{\tab}{\panel{table}}
\makeatletter
\newcommand{\partline}{}
\newcommand{\division}[1]{\clearpage\refstepcounter{part}\addcontentsline{toc}{part}{Part \thepart. #1}
\gdef\partline{{\color{sea}\large\bfseries Part \thepart\quad #1\par}\medskip\hrule\bigskip\global\let\partline\relax}}
\renewcommand{\@makechapterhead}[1]{{\parindent0pt\raggedright\partline
{\color{sea}\bfseries\@chapapp\ \thechapter\par}\medskip
{\LARGE\bfseries\color{navy}#1\par}\vspace{14pt}}}
\renewcommand*\l@part[2]{\par\vskip4pt{\noindent\color{sea}\bfseries #1\par}\nobreak}
\renewcommand{\l@chapter}[2]{\@dottedtocline{0}{0em}{1.65em}{#1}{#2}}
\makeatother
\begin{document}
\thispagestyle{plain}
{\raggedright\Large\bfseries\color{navy}Quasilinear-Time Exact Sampling on Integer Fibers\par}
\smallskip\noindent Ayu Tukimiya
\par\medskip
{\footnotesize\linespread{1.05}\selectfont\noindent
For a fixed integer matrix with a total row and fixed positive rational weights, we sample exactly from factorially weighted fibers with arbitrary binary margins. Including emptiness testing and setup, expected bit time is quasi-linear in input length and expected fair-bit use is within a constant of output entropy. We locate all modes by circuit proximity, build directional envelopes on a common fan and reveal address bits as needed, drawing any remaining bits only on acceptance. The estimates allow cells on different scales, including zeros.\par}
\medskip
{\linespread{1}\fontsize{10pt}{10.3pt}\selectfont
\noindent\textbf{Contents}\par\makeatletter\@starttoc{toc}\makeatother}
\division{Results and applications}
\ch{Conditional sampling}{Conditional sampling at the boundary}{intro}
A table with both row sums and both column sums equal to two has three possible upper left entries. Uniform sampling gives each probability $1/3$. If the four cells were independent Poisson variables with a common mean before conditioning, the probabilities would be
\[
                 (1/6,\ 4/6,\ 1/6).
\]
Indeed, the central table has four ones. Each extreme table has two twos, which contribute a factor $1/(2!2!)$. Even on three points the choice of law matters.

We ask for a single draw of the entire table. If its entries have a million digits, we should expect to pay for writing them. Should we also have to pay once for every individual represented by a count? And when most of the digits are predictable, how many independent random bits must we supply?

\topic{A moving boundary}
Draw $h$ objects without replacement from $h^2$ objects, of which $h$ are marked. For $h\ge2$ the number $X$ of marks drawn has support $\{0,\ldots,h\}$ and mean one. Its probabilities satisfy
\[
 \frac{\Pr(X=x+1)}{\Pr(X=x)}
 =\frac{(h-x)^2}{(x+1)(h^2-2h+x+1)}.
\]
Thus a list of probabilities grows with $h$, even though the expectation stays fixed. The distribution on $\N$ with probabilities $2^{-x-1}$ gives a useful reference code. The expected length of the unary code for $X$ is $\E(X+1)=2$, so its entropy is at most two bits. A uniform address in the support could cost arbitrarily more.

The associated table has entries
\[
 \begin{pmatrix}
 X&h-X\\ h-X&h^2-2h+X
 \end{pmatrix}.
\]
Dividing its fitted counts by $h^2$ sends three proportions to zero. All four fitted counts are positive for each $h>1$. Deleting cells forced to vanish therefore does nothing to stabilize the proportions.

\topic{A strip in two dimensions}
Now consider three layers. In layer $i$ take both first margins equal to $2a_i$ and the total equal to $4a_i$. Write $t_i$ for its upper left cell. Fix the remaining two-dimensional margin by imposing
\[
        t_1+t_2+t_3=a_1+a_2+a_3 .
\]
The other three aggregate entries then follow by subtraction. With unit weights the central point $t_i=a_i$ is a mode. Write
\[
        (t_1,t_2,t_3)=(a_1+u,a_2+v,a_3-u-v).
\]
For $a_1=a_2=h$ and $a_3=b_*$, the exact region is
\[
       |u|,|v|\le h,\qquad |u+v|\le b_* .
\]
The long direction $(1,-1)$ leaves the third layer unchanged. Either coordinate axis alone consumes capacity in that layer. An axis-aligned rectangle enclosing the strip can consequently have a very low fraction of feasible points.

\fig{\begin{tikzpicture}[scale=.305]
\foreach \a/\offset in {4/0,1/10,0/20}{
\begin{scope}[xshift=\offset cm]
\draw[gray!55] (-4,0)--(4,0) (0,-4)--(0,4);
\draw[sea,fill=sea!12,thick] (-4,4)--(-4,4-\a)--(4-\a,-4)--(4,-4)--(4,-4+\a)--(-4+\a,4)--cycle;
\foreach \x in {-4,...,4}{\foreach \y in {-4,...,4}{
\pgfmathtruncatemacro{\ok}{abs(\x+\y)<=\a}
\ifnum\ok=1\fill[navy] (\x,\y) circle (.095);\fi}}
\fill[rust] (0,0) circle (.23);
\node at (0,-5.5) {$b_*=\a$};
\end{scope}}
\end{tikzpicture}}{The same lattice at $h=4$. The mode is marked in red. The horizontal reach from the mode contracts from four to zero while the diagonal reach stays four.}

There is a second scale even in the long direction. The mass need not fill the feasible interval uniformly. In a balanced layer, moving $k$ places from the center multiplies its weight by
\[
         \prod_{\ell=1}^k
         \left(\frac{h-\ell+1}{h+\ell}\right)^2 .
\]
For $1\le k\le h/2$ the negative logarithm is comparable to $k^2/h$. This follows by bounding each log ratio by constants times $(2\ell-1)/h$ and summing the odd integers. The substantial part of a long diagonal has length of order $\sqrt h$.

\topic{Two resources}
We encode integers in binary, including a sign for signed data. The input length $L$ counts the whole right-hand side. The output uses ordinary integer coordinates. The machine draws individual independent fair bits and pays for all arithmetic. The notation $\soft(L)$ allows a fixed power of $\log(2+L)$.

Random bits used to resolve a comparison count even when the proposed point is discarded. This matters in the balanced example. A proposal carrying an address of length about $\frac12\log_2 h$ may be rejected with constant probability. Paying for that address afresh on every attempt can multiply the leading entropy cost.

The construction below puts two decisions in a particular order. First it tries to certify acceptance or rejection for a whole box of points. A decision may require the entire address. Any unread suffix is drawn on acceptance and discarded on rejection. The probability of needing a finer box will be controlled on average, including boxes adjacent to a face.

\ch{Earlier algorithms}{What earlier algorithms guarantee}{prior}
Several computational tasks arise from the same conditional distribution. It helps to specify which object an algorithm returns and which operations it charges for.

\topic{Conditional laws and moves}
For independent Poisson counts of means $w_i$, conditioning on $Ax=b$ cancels the exponential factors. The remaining normalizer is an $A$-hypergeometric sum \cite{TKT}. Evaluating its derivatives yields moments. An exact sample can have a short description even when writing the normalizer as a reduced fraction is expensive.

A Markov basis connects the points of every nonnegative fiber by moves \cite{DS,survey}. Combined with a suitable transition rule it gives a chain with the required stationary law. Connectivity alone gives no stopping rule for an independent exact draw. Here a finite set of moves will play a different role. We use it to certify an optimum, then generate fresh proposals from that optimum.

\topic{Deletion of individuals}
Use the notation of \see{main} and assume $N>0$ and $P(b)>0$. Let $A_i$ denote column $i$, and write $P(b)=\sum_{Ax=b}q(x)$ with the summation over nonnegative integers. Deleting a uniformly chosen individual gives type $i$ with probability
\[
        \frac{w_i P(b-A_i)}{N P(b)} .
\]
To see this, multiply the summand by $x_i/N$ and set $x'=x-e_i$. The remaining weight is $w_iq(x')/N$. Conditional on the deleted type, the residual table therefore has exactly the smaller conditional law.

This identity explains the direct approach of Mano and Takayama \cite{MT}. Their Algorithm 2.8 and Proposition 2.9 use a rational arithmetic model with initialization separated out. The path takes $N$ deletions. Sequential likelihood methods \cite{M25} also motivate asking when fitted counts give the exact transition probabilities. Equality of a fitted count and a conditional expectation requires justification.

When $N$ is binary, a path of length $N$ can be exponentially longer than a count vector. Moreover, forgetting the order loses randomness. Conditional on a final table $x$, the deletion sequences are equiprobable and number
\[
                  N!/\prod_i x_i! .
\]
The entropy of the path exceeds the entropy of the table by the expectation of the logarithm to base two of this number.

\topic{One-dimensional generators}
In the independence model one can expose successive cells by hypergeometric draws, as in the setting of Patefield's AS 159 \cite{Patefield}. H2PE \cite{KS} is an important specialized generator. A central region and rapidly decreasing tails can avoid a long traversal of the support. The choice of floating-point tests in a software implementation is a separate issue from the underlying rejection identity.

Devroye \cite{Dev} gives a rejection method for discrete log-concave distributions. Chewi and coauthors \cite{Chewi} study the number of queries needed to build envelopes under shape restrictions. A query to our factorial mass may involve counts of order $2^L$. We therefore give the cost of obtaining both the mode and the comparison at every requested precision.

A tempting multivariate extension samples one coordinate at a time. For the three-layer example the first marginal contains a convolution
\[
 Q_1(t)\sum_s Q_2(s)Q_3(T-t-s),
\]
where $Q_i$ is the layer mass. A cheap formula for a single ratio of $Q_i$ need not evaluate this sum. Our proposals move all coordinates jointly.

\topic{Approximation and exactification}
Sandhu \cite{Sandhu} gives polynomial-time algorithms for evaluating log probabilities and drawing approximate conditional samples for Poisson models with a fixed Presburger conditioning family. Here we ask what additional information suffices to sample exactly.

Consider a finite support and suppose one can certify log probabilities of additional prefix events in time polynomial in the input and requested precision. Suppose also that zero-probability prefix events can be recognized in polynomial time. Then there is a direct route to exact sampling.

Indeed, encode the count vector by a bounded binary string of length $O(L)$. If a child has zero mass, take the other branch deterministically. Otherwise subtract the log probability of the parent from that of its left child. Project the approximate difference onto the nonpositive half-line. Exponentiating on the negative half-line turns an absolute log error into at most the same probability error. Compare an independent uniform threshold with successively tighter intervals. At precision $p$ the chance of ambiguity is $O(2^{-p})$, so a polynomial precision cost has finite polynomial expectation.

For a fixed number of coordinates, prefix restrictions in this encoding are integer intervals on successive counts. A probability algorithm must cover these additional restrictions for the reduction to apply. The reduction makes many calls and draws fresh thresholds. It supplies neither the time estimate nor the additive bit estimate proved below.

\topic{Generating from bits}
Knuth and Yao \cite{KY} relate decision trees to entropy. Han and Hoshi \cite{HH} study interval conversion. Devroye and Gravel \cite{DG} analyze the bit cost of rejection using bounds on regions. The common issue is what information is necessary before a decision can be certified. We read both streams only as far as the decision requires, then complete any unfinished address on acceptance.

\tab{\begin{tabular}{@{}p{.33\linewidth}p{.59\linewidth}@{}}
\toprule Method & Object and cost to inspect\\\midrule
Markov moves & A path on a fiber. Mixing depends on the transition rule.\\
Deletion & A sequence of types. Count the steps and the cost of each transition.\\
Shape oracle & An envelope. Charge for implementing each oracle call.\\
Log probabilities & Certified event values. Exact conversion needs additional decisions.\\
Bit trees & Samples from a described law. Tree construction may be expensive.\\
This work & One count vector. Charge for setup, certified tests and output.\\\bottomrule
\end{tabular}}{Comparisons by computational task. No lower bound on other possible implementations is intended.}

\topic{A common cost convention}
Consider a fixed family of balanced tables with $N$ observations. Three possible descriptions of the output have very different lengths. An ordered list of observations already has $N$ positions. A count vector needs only $O(\log N)$ bits. A lookup table storing a probability at every feasible count can nevertheless be much larger than either a single count or the binary input.

For a balanced two-by-two table of total $4h$, there are $2h+1$ admissible upper left counts. Even if the probabilities were each stored as a single machine word, a complete list would have length linear in $h$. The binary input length is of order $\log h$. Precomputing the list once and using a constant-time lookup would measure a different cost from the one considered here.

A similar distinction applies to exact randomness. Drawing a uniformly random ordering of all observations and reporting its table can be correct under an appropriate permutation model. Many orderings produce the same table. The bits spent distinguishing those orderings are absent from the entropy of the count vector. Thus changing only the representation returned to the user can change which resource bounds are meaningful.

For these reasons we charge from the first inspection of the margins through the writing of a single compressed output. Fixed arrays such as the directions of the fan can be shared across every right-hand side. An array indexed by the support of a particular table cannot be shared in this way.

\topic{Optimization and arithmetic}
Proximity bounds for separable convex optimization \cite{HS} and Graver augmentation \cite{HOW} motivate the search for a small list of candidates. Here the smooth objective has a derivative involving $\log x$, whereas the integer objective has a difference involving $\log(x+1)$. We compare them directly.

The numerical dependencies are more limited than a general multivariate root solver. We use exact fixed-format elimination followed by certified univariate isolation \cite{SM}. For long factorial ratios we give a rational series construction. It avoids needing large-argument log-gamma evaluations. Fast integer multiplication \cite{HV} is charged at the lengths actually encountered.

\ch{Main results}{Main results and scope}{main}
Fix $A\in\Z^{s\times m}$ with a row of ones. Fix $w\in\Q_{>0}^m$. Let $N$ be the entry of $b\in\Z^s$ on the total row. Define
\[
 \F_b=\{x\in\N^m:Ax=b\},\quad
 q(x)=\prod_{i=1}^m\frac{w_i^{x_i}}{x_i!}.
\]
If the fiber is nonempty, let $\pi_b$ be the normalization of $q$ on it and put
\[
 H=\sum_{x\in\F_b}\pi_b(x)\log_2(1/\pi_b(x)).
\]
Natural logarithms are written $\log$. The empty outcome is a distinct symbol. No entropy convention for an empty probability space is required.

\result{A}{One exact draw}
There is an algorithm returning the empty symbol precisely on empty fibers and otherwise returning a point with distribution $\pi_b$. Its expected bit cost, including input-dependent preparation and output, is $\soft_{A,w}(L)$. Its expected number of proposals is $O_{A,w}(1)$.

\result{B}{Fair bits in the same execution}
For every nonempty fiber the number $\mathcal B$ of independent fair bits consumed by the algorithm of Theorem A satisfies
\[
             H\le\E\mathcal B\le H+O_{A,w}(1).
\]
The constants in both statements are uniform in $b$.
The proof starts in \see{prox} and concludes in \see{cost}. The key distinction is between the random cost of deciding a proposal and the cost of writing down a successful address.

\topic{The geometric input}
For a nonempty real feasible set let $I$ be the union of the supports of its points. Restrict the columns to $I$ and write $r=\dim\ker A_I$. On this face let $a$ minimize
\[
       \Phi(x)=\sum_{i\in I}
       \bigl[x_i\log(x_i/w_i)-x_i\bigr],
\]
with zero contribution at zero. We extend $a$ by zeros. A circuit is a nonzero kernel vector of minimal support, scaled to relatively prime integer entries. For $r>0$ let $C_I$ be the largest infinity norm of such a circuit.

\result{C}{Every mode}
For arbitrary positive real weights, every integer maximizer $y$ of $q$ satisfies
\[
                   \|y-a\|_\infty<rC_I
                   \qquad(r>0).
\]
For $r=0$ any feasible integer point equals $a$.
See \see{prox} for the strict inequality and an example approaching it.

\lead{Algorithmic consequence}
For fixed positive rational weights the entire list of integer modes, including the empty list, is computable deterministically in $\soft_{A,w}(L)$ bit operations. The proof in \see{modes} tolerates spurious algebraic candidates. It avoids a numerical decision about which branch contains the positive solution.

\topic{Control of rejection}
A user may wish to spend more on preparation to reduce subsequent rejection. The following statement specifies the extra conditions needed for that trade.

\result{D}{Certified refinement}
On a nonempty fiber with $d>0$ free dimensions, use the labeled proposal of \see{algorithm}, the explicit bound $W/Z\le C$ of \see{scales} and Proposition~\ref{cert}. For each fixed $0<\varepsilon<1$ a modified proposal has acceptance probability at least $1-\varepsilon$. Theorems A and B persist with constants also depending on $\varepsilon$ and $C$. Empty fibers and zero-dimensional faces retain the deterministic treatment of \see{cost}. See \see{refine}.

The tolerance concerns wasted trials. The output probabilities are exact at every fixed setting. We prove A and B before introducing the modified proposal.

\topic{Quantifiers}
There is no lower bound on a positive cell proportion. The dimension may be chosen arbitrarily when the model is specified. Once chosen, the matrix, its coefficients and the activities stay fixed. Even the number of cones can be large. The result gives no polynomial dependence on the encoding of a variable matrix.

The proof allows finite data specific to $A$. Constructing them once in a single invocation adds a model-dependent constant. In contrast, constructing a list whose length depends on $N$ cannot be charged this way. The tables of computed examples in \see{checks} use enumeration for independent verification.

The same bounds apply uniformly to all right-hand sides, including those on the boundary.

\clearpage
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\topic{Formal verification in Lean 4}
\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
The Lean proofs of Theorems A and B use a single statement, \texttt{Exact.theoremAB}. For each fixed model and choice of positive rational weights, it gives one sampler and one set of bounds valid for every right-hand side. Thus the expected running time and the expected number of fair bits refer to the same execution.

The proximity bound for every mode (Theorem C) appears as \texttt{Proximity.theoremC}. The separate result \texttt{Modes.allModes\_bitMachine} gives an algorithm that lists all modes without repetition. For Theorem D, \texttt{Refined.theoremD} allows the sampler and its bounds to depend on the tolerance $\varepsilon$, while retaining the exact output law.

These declarations belong to the \texttt{EntropyFiber} namespace. The \href{https://github.com/satoof2/entropy-efficient-integer-fibers}{GitHub repository for this paper} contains the proofs under \texttt{lean/EntropyFiber}. There, \texttt{Contracts.lean} states the sampling guarantees and \texttt{Audit.lean} checks the theorem signatures. To build the proofs and check their axiom dependencies, run the following command from the \texttt{lean} directory.
\begin{verbatim}
bash scripts/check.sh
\end{verbatim}

\ch{Intervals and cones}{From an interval to a fan of cones}{picture}
A fitted point, an expectation and a mode answer three questions. Where does the continuous objective attain its minimum? What is the average count after conditioning? Which table has largest probability? Even in two cells these answers can differ.

Take the total to be two and weights $(1,2)$. The count of the first type has probabilities $(4,4,1)/9$. Its mean and fitted value are $2/3$, while both zero and one are modes. For a difference between the first two notions, take a two-by-two table with every margin one and odds ratio four. Its upper left cell has mean $4/5$. The fitted value solves $t^2=4(1-t)^2$ and is $2/3$.

\topic{Moving away from a mode}
Choose a mode and consider relative masses $r(k)$ on one side with $r(0)=1$. The successive ratios decrease. If $r(n)\le1/2$, the block from $tn$ through $(t+1)n-1$ has envelope height $2^{-t}$. Its total envelope mass is $n2^{-t}$. Normalizing the blocks gives a geometric draw followed by a uniform address.

For $n=16$, a first bit of zero restricts the address to $0,\ldots,7$. A second bit of one restricts it to $4,\ldots,7$. If even the far endpoint passes the threshold, every remaining address is acceptable. The final two bits then distinguish four equally likely completions. If even the near endpoint fails, those bits never have to be drawn.

\topic{Changing coordinates}
Return to $(u,v)$ in the strip. Moving first by $(k,0)$ and then by $(0,-k)$ cancels the movement of the third layer. Either intermediate step may be impossible although the final point is feasible. Multiplying separate penalties for the two moves can drastically underestimate the target mass.

Instead choose consecutive rays from the circular list
\[
 (1,0),\ (0,1),\ (-1,1),\
 (-1,0),\ (0,-1),\ (1,-1).
\]
In each resulting sector the two generators move each cell in compatible directions. For example
\[
       (u,v)=k_1(1,-1)+k_2(1,0)
\]
changes the layer coordinates by $(k_1+k_2,-k_1,-k_2)$. A narrow third layer constrains only $k_2$. The product of the two individual upper bounds is now safe.

\topic{Sharing the origin}
All six sectors contain the origin. A nonzero point on a ray belongs to two sectors. Dropping one copy by making a sector open would change the simple product law of its addresses. We keep the labels until the end and split the desired mass equally over all labels of a point.

The one-dimensional version makes the effect visible. With two cells, total two and equal weights, relative masses about $(1,1)$ are
\[
                  1/2,\quad 1,\quad 1/2.
\]
Adding the contributions of both closed rays without a correction gives $1/2,2,1/2$. The probability of the central point would rise from $1/2$ to $2/3$. Dividing each of its two contributions by two repairs the law.

\ch{The sampler}{The sampler in one pass}{algorithm}
After removing forced zeros, let $d$ denote the remaining kernel dimension and $B$ an integer basis matrix of its full lattice. Let $y$ be any certified mode. Use the coordinates
\[
 R(z)=q(y+Bz)/q(y),\qquad Z=\sum_{z\in\Z^d} R(z),
\]
with $R=0$ outside the feasible set. A label $j$ specifies a closed cone with unimodular generator matrix $U_j$. Its points have coordinates $z=U_j k$ for $k\in\N^d$. Let $m(z)$ count labels containing $z$.

For each generator take the power-of-two width $n_{ji}$ from \see{scales}. Define
\[
 V_j=\prod_i n_{ji},\quad W_j=2^dV_j,\quad W=\sum_j W_j.
\]
Writing $k_i=n_{ji}t_i+a_i'$ with $0\le a_i'<n_{ji}$, set
\[
       K=\sum_i t_i,\qquad E_j(k)=2^{-K}.
\]
Here primes distinguish address digits from fitted counts. The procedure never uses the value of $Z$.

\topic{Preparation}
\begin{enumerate}
\item Check consistent totals, affine equations and real feasibility. Restore removed zeros whenever returning a point. Resolve total zero and a zero-dimensional real face directly.
\item Form the square system of \see{modes}, invert its Jacobian determinant by an extra equation and eliminate after substituting $b$. Enclose all real coordinate roots to width one.
\item Expand their Cartesian products by the radius of Theorem C. Enumerate integer points in these boxes, filter by feasibility and certify modes by Graver moves. Return empty if the list is empty.
\item Choose the first mode in lexicographic order. Retrieve the fan of \see{fan}, compute all widths and form the cumulative sums of $W_j$.
\end{enumerate}

\topic{One trial}
\begin{enumerate}
\item Draw $j$ with probabilities $W_j/W$ by the interval procedure of Appendix~\ref{aux}. Independently count ones before the first zero on each of $d$ fresh streams to obtain $t_i$.
\item Start empty binary prefixes for the residues $a_i'$ and for an independent uniform $U$ in $[0,1]$.
\item For $p=1,2,\ldots$, read one bit of each unfinished residue, most significant first, and one more bit of $U$. Let $Q=[l,h]$ be the integer box of possible $k$.
\item If any coordinate can be both zero and positive, use $[0,1]$ for the range of the acceptance threshold. Otherwise determine $m$ from the zero pattern (Section~\ref{sec:labels}). By Lemma~\ref{monotone} it suffices to enclose
\[
       2^K R(U_j h),\qquad 2^K R(U_j l)
\]
to width $2^{-p-4}$ each. Use the lower endpoint for $h$ and the upper endpoint for $l$, divided by $m$. Intersect with $[0,1]$.
\item If the upper endpoint for $U$ is strictly below the range, complete the remaining residues uniformly and return $y+BU_j k$. If the lower endpoint is strictly above the range, discard this trial and restart at step 1. Otherwise continue at step 3.
\end{enumerate}
The same uniform variate $U$ is retained throughout a trial. Each new bit refines a previous decision problem. Redrawing $U$ on an ambiguous box would impose a different experiment.

\topic{What must be proved}
A specified label and point have proposal probability $E_j(k)/W$. The intended conditional acceptance probability is
\[
              f_j(k)=\frac{R(U_jk)}{m(U_jk) E_j(k)}.
\]
Their product sums to $R(z)/W$ over all labels. This computation leaves three substantive questions. Why is $W/Z$ bounded? How can the two endpoints be certified without an enormous factorial? How much information about unsuccessful addresses has been revealed? Chapter~\ref{scales} answers the first question and \see{arith} the second. Chapters~\ref{reject} and~\ref{cost} together answer the third.

\ch{Applications}{Applications in algebraic statistics}{apps}
The output representation is especially useful when a data set consists of many observations of a fixed collection of types. A count vector can determine the statistic of interest without identifying any individual observation.

\topic{Two groups}
Suppose two groups have sizes $c$ and $N-c$ and the total number of successes is $r$. With a fixed ratio $\omega$ of success odds, the first success count has mass proportional to
\[
        \binom ct\binom{N-c}{r-t}\omega^t.
\]
Equal odds give the central hypergeometric law. General fixed rational odds give Fisher's noncentral law. Conditioning on $r$ removes a common intercept in logistic regression. If the slope is to be varied as part of the input, our constants need not be uniform in the resulting odds.

A single count determines the four cells. The entropy paid for the whole table is therefore exactly the entropy paid for that count. This observation also applies to the reduced coordinates used below.

\topic{Three distinct odds}
In a two-by-three table let column totals be $c_i$ and let $t_i$ count successes in column $i$. With $\sum t_i=r$ and odds $(1,2,5)$ the unnormalized mass is
\[
 2^{t_2}5^{t_3}\prod_{i=1}^3 \binom{c_i}{t_i}.
\]
If the last two odds agreed we could merge the columns for the first draw. Here the contribution of their sum $s$ is the coefficient of $z^s$ in
\[
             (1+2z)^{c_2}(1+5z)^{c_3}.
\]
A common tilt rescales both arguments and leaves their ratio unchanged. A joint proposal avoids computing the coefficient.

For instance, if the column sizes are $(h,h,1)$, the support in the $(t_1,t_2)$ plane consists of at most two consecutive diagonals. Both may be long. A transfer from column one to column two keeps the third column fixed. The small column controls the transverse scale without forcing every proposal to be short.

\topic{Layered association}
In a stratified two-by-two study one might condition on both margins within each layer and also on the aggregate two-by-two table. The remaining statistic could measure heterogeneity of association. Writing $\omega_i$ for the cross-product ratio of the four activities, the law has factors
\[
     \omega_i^{t_i}\binom{c_i}{t_i}
                \binom{n_i-c_i}{r_i-t_i}
\]
subject to $\sum t_i=T$. A common multiplier on all odds cancels exactly. Thus the null model of common association requires no estimate of that multiplier.

One direct method draws all but one layer independently under a common tilt, fills in the missing count and accepts according to its relative mass. Its acceptance probability can depend strongly on the tilt. The joint construction uses the original constrained mode and directions. For fixed layer count the theorem covers highly unequal layer totals.

\topic{Other fixed models}
Structural zeros delete columns before the model is fixed. A hierarchical model specifies collections of margins by incidence rows. In ranking data each complete ranking can be a type and each reported pairwise comparison a row. The number of types in the last example is factorial in the number of items, which explains the need to fix that number before applying a dimension-dependent bound.

\tab{\begin{tabular}{@{}p{.36\linewidth}p{.56\linewidth}@{}}
\toprule Conditioning & Sufficient output\\\midrule
Two groups & First success count\\
Three groups & First two success counts\\
$K$ strata & $K-1$ upper left entries\\
Hierarchical margins & Allowed cell counts\\
Pairwise ranking totals & Multiplicities of rankings\\\bottomrule
\end{tabular}}{Theorems A and B apply when the displayed representation determines the original counts. The last two rows retain all allowed types.}

\topic{Conditional tests}
Let $S$ increase with disagreement with the null model. Given the conditioning statistic, append independent simulated values to the observed value. Exchangeability under the null yields a rank test. With ties one may count all equal simulated values against rejection. The resulting finite test is conservative. Its computation does not return the exact rational sum of the probabilities of all more extreme tables. Chapter~\ref{models} proves the rank bound and gives the matrices behind the examples.

\ch{Numerical checks}{Numerical checks and practical costs}{checks}
We report three different experiments. Only the first includes timing. The other two use sums over the entire finite support to determine acceptance probabilities. Appendix~\ref{repro} specifies the inputs and accompanying programs.

\topic{A hypergeometric prototype}
For $(N,r,c)=(4096,2048,2048)$ a one-dimensional program subdivided each side of the mode into rectangles. The subdivision parameter $s$ in this experiment counts refinement bits. The program retained geometric tails. It evaluated endpoint ratios by finite products whose lengths grow with the displacement.

\tab{\begin{tabular}{@{}rrrrr@{}}
\toprule $s$& Setup (ms)& Draw (ms)& Accepted & Bits\\\midrule
0&0.049&220.451&1.80\%&490.01\\
3&16.874&2.941&15.79\%&57.78\\
6&143.854&0.165&72.29\%&14.13\\
9&1162.061&0.089&97.72\%&10.30\\\bottomrule
\end{tabular}}{Recorded wall times and requested bits per output over 300 outputs per setting. The draw column excludes preparation and includes retries. Acceptance is empirical.}

For one output the observed cost at depth six was much lower than at depth nine. If one reuses the setup, the latter saves about $0.076$ ms per output. The difference in setup times is about $1018$ ms. Dividing these quantities suggests a crossover near thirteen thousand draws on this run. This arithmetic illustrates sensitivity to the use case, with no estimate of timing uncertainty.

For $(4096,64,64)$ the observed acceptance at depths six and nine was the same, $67.87\%$. A minimum rectangle width of two prevents further refinement there. The construction of \see{refine} allows singleton intervals.

\topic{Two free coordinates}
Use the three layers $(n_i,r_i,c_i,\omega_i)$
\[
 (20,2,15,1/7),\quad(30,17,4,9/2),
 \quad(40,21,19,2/3).
\]
The cone program searched for half-height widths and used the sum of envelopes at a point as its rejection denominator. The residual method used independent layer laws $p_i(t)\propto Q_i(t)z^t$. If it fills layer $j$, its acceptance is
\[
              \frac{\Pr_z(\sum_i X_i=T)}{\max_t p_j(t)}.
\]
Indeed the proposed other layers have their product law and the missing probability supplies precisely the final factor.

\tab{\begin{tabular}{@{}rrrrr@{}}
\toprule $T$&$z$& Points & Cone & Residual\\\midrule
12&1&15&.074781&.752502\\
12&1/8&15&.074781&.003255\\
3&1&9&.062547&.000000214\\
3&1/100&9&.062547&.271893\\\bottomrule
\end{tabular}}{Acceptance probabilities from rational sums, rounded for display. The residual program chooses a layer with smallest peak probability.}

The factor $z^T$ cancels on the support. Hence changing $z$ leaves the target unchanged. It also leaves all ratios used in the cone table unchanged. The residual proposal samples before imposing the total, so this invariance does not extend to its efficiency.

\topic{Three free coordinates}
The four-layer program used twenty closed cones, label correction and the one-step widths with multiplier eight. It verified envelope domination separately on every tested support. Its treatment of faces deliberately retains all twenty labels even on the singleton.

\tab{\begin{tabular}{@{}lrrr@{}}
\toprule Case& Points&Modes&Acceptance\\\midrule
small&19&1&.0000216484\\
ties&6&6&.0000732422\\
biased&44&1&.0000173945\\
face2&7&1&.0000167847\\
face1&5&1&.0000170484\\
singleton&1&1&.0000122070\\
wide&6181&1&.0000504739\\\bottomrule
\end{tabular}}{Full-support checks on 6,263 points. The last column gives the exact kernel's probability rounded to ten decimal places. Modes came from enumeration.}

These small values have a direct explanation. Even when all three preliminary scales equal one, widths eight give $8^3$ addresses per block. Summing all blocks multiplies this by eight, and twenty labels give $81920$ units of proposal mass. With a singleton the relative target mass is one. The result is $1/81920$.

The experiment checks the law of a trial, including its low acceptance. It does not implement the root isolation, the certified arithmetic for long displacements or the stopping rule in their entirety. In particular it gives no empirical estimate of the running time of a fully optimized implementation.

\division{Proofs}
\ch{Faces and proximity}{Faces, circuits and proximity}{prox}
Our first task is deterministic. Given the margins, we want a bounded region containing every maximizer of the integer mass. Its location may involve algebraic numbers, but its radius must be independent of the margins. The smooth center from \see{main} gives such a location. The proof uses the signs of feasible displacements twice, first to keep a step inside the fiber and then to compare two different objectives.

\topic{Real feasibility before integrality}
Write $P_b=\{x\in\R^m:x\ge0,\ Ax=b\}$. The total row gives
\[
            0\le x_i\le N\quad(x\in P_b).
\]
A negative total is impossible. A zero total forces $x=0$, so testing all equations settles both real and integer feasibility. Assume $N>0$ in the remaining argument.

Form the fixed polytope
\[
             P=\operatorname{conv}\{A_1,\ldots,A_m\}.
\]
For $x\in P_b$ the numbers $x_i/N$ are convex coefficients representing $b/N$. Conversely multiplying any such coefficients by $N$ gives a real feasible point. Thus
\[
                   P_b\ne\varnothing
                  \iff b/N\in P.
\]
The converse only supplies real coefficients. For instance, the segment with endpoints $(1,0)$ and $(1,2)$ contains $(1,1)$, yet with total one the only possible integer tables put the entire unit in a single column.

\lead{Redundant rows}
The affine hull matters if the given statistics satisfy linear identities. Checking the facets in coordinates on that hull without first checking the identities could accept inconsistent data. Compute fixed rational equations for the affine hull and fixed rational inequalities for its relative facets. Clear denominators once. The test for a row $u^\top p\le v$ is
\[
                        u^\top b\le Nv.
\]
There are constantly many comparisons of integers of $O(L)$ bits. The equality tests recording the minimal face cost the same.

\topic{The coordinate set of the face}
Let $F$ be the intersection of $P$ with all its facet hyperplanes tight at $p=b/N$. Define
\[
                 I_F=\{i:A_i\in F\}.
\]
This definition keeps repeated columns, even when several different types have identical statistics.

\begin{lemma}\label{facelemma}
The set $I_F$ equals the union $I$ of supports of real feasible points. There is one real feasible point positive simultaneously on all of $I$.
\end{lemma}
\begin{proof}
Take a facet inequality $u^\top p\le v$ tight at $p$. Its slack in a feasible representation is
\[
   0=v-u^\top p
    =\sum_i (x_i/N)(v-u^\top A_i).
\]
Every term is nonnegative. A positive coefficient therefore requires zero slack. Applying this to every active facet gives $I\subseteq I_F$.

For the reverse inclusion fix $i\in I_F$. If $A_i=p$, the representation using that column alone suffices. Otherwise move from $A_i$ through $p$ a little farther, to
\[
                    p'=p+\delta(p-A_i).
\]
Each tight equality remains tight because both endpoints satisfy it. All other facet slacks at $p$ are strictly positive. Finiteness allows a single $\delta>0$ small enough to keep them nonnegative. Hence $p'\in F$ and
\[
           p=\frac{\delta}{1+\delta}A_i+
                    \frac1{1+\delta}p'.
\]
Expanding $p'$ as a convex combination gives a feasible representation using column $i$ positively. Average one such representation for each $i\in I_F$ and multiply by $N$. Every desired coordinate receives at least one positive contribution.
\end{proof}

We now drop the forced zeros. This preserves each mass because $w_i^0/0!=1$. Extension by zeros is a bijection on integer supports, so it also preserves entropy. All statements on the face can be read in the original coordinates by this extension.

\topic{Existence and positivity of the fit}
We use the convention
\[
         \phi_i(t)=
          \begin{cases}
           t\log(t/w_i)-t,&t>0,\\
           0,&t=0.
          \end{cases}
\]
The function is continuous at zero. On $(0,\infty)$ its first two derivatives are $\log(t/w_i)$ and $1/t$. Strict convexity extends to a segment starting at zero since for $b_0>0$ and $0<\lambda<1$,
\[
 \phi_i(\lambda b_0)-\lambda\phi_i(b_0)
               =\lambda b_0\log\lambda<0.
\]
The sum $\Phi$ therefore has a unique minimizer $a$ on the nonempty compact real feasible set.

\begin{lemma}\label{positive}
For every $i\in I$, $a_i>0$. For each $c\in\ker A_I$,
\[
                  \sum_i c_i\log(a_i/w_i)=0 .
\]
\end{lemma}
\begin{proof}
Choose the point $u$ from Lemma~\ref{facelemma} and let $S$ be the set of zero coordinates of $a$ on $I$. On the segment $a+t(u-a)$, each coordinate in $S$ contributes
\[
         tu_i\log t+tu_i(\log(u_i/w_i)-1).
\]
Each remaining coordinate contributes a change of order $O(t)$ by differentiability near its positive starting value. Consequently
\[
 \Phi(a+t(u-a))-\Phi(a)
       =t\log t\sum_{i\in S}u_i+O(t).
\]
If $S$ is nonempty, division by $t$ gives a quantity tending to minus infinity. This contradicts minimality. The estimate only needs to hold for this particular input. No uniform lower bound on $a_i$ was used.

For fixed $c$ and sufficiently small $|t|$ the point $a+tc$ is feasible for either sign of $t$. Differentiating at zero gives the equation.
\end{proof}

\lead{Why the face is needed}
A zero forced by an equation can never be perturbed into a positive value. At such a coordinate the expression $\log(a_i/w_i)$ has no finite meaning. Restriction to $I$ removes precisely these obstructions to differentiating in every kernel direction.

\topic{Circuits with prescribed signs}
Write $v=y-a$ for an integer mode $y$. If $v\ne0$, define the cone
\[
 \mathcal K(v)=\{c\in\ker A_I:
      c_i v_i\ge0,\quad c_i=0\ \text{if }v_i=0\}.
\]
We call its elements conformal to $v$. For any sum of such vectors with nonnegative coefficients the absolute values add coordinate by coordinate. In particular no line passes through the origin inside $\mathcal K(v)$.

\begin{lemma}\label{circuits}
There are linearly independent primitive integer circuits $c_1,\ldots,c_s$ conformal to $v$ and positive real numbers $\lambda_\ell$ with
\[
        v=\sum_{\ell=1}^s\lambda_\ell c_\ell,
              \qquad s\le r .
\]
\end{lemma}
\begin{proof}
On the cone, the linear functional
\[
              c\longmapsto\sum_i\operatorname{sgn}(v_i)c_i
\]
equals $\|c\|_1$. Its level set at one is a bounded polytope. Express $v/\|v\|_1$ as a convex combination of vertices of this slice. Rays through the vertices are extreme because a decomposition into nonparallel vectors of the cone would normalize to a nontrivial convex decomposition of the vertex.

Take such a ray through $c$ with support $S$. If the kernel on $S$ had dimension at least two, choose a vector $h$ supported there and independent of $c$. For sufficiently small positive $\delta$ the two vectors
\[
                         c\pm\delta h
\]
retain the signs of $c$. Their average is $c$, contrary to extremality. Thus the kernel on $S$ has dimension one. A vector with strictly smaller support would lie in this kernel without being proportional to $c$, which proves minimality.

The kernel on $S$ is defined over the rationals. Clear the denominators of a rational basis vector, divide by the common divisor and choose its sign to point into the cone. Absorb the change of length into the coefficient.

Finally suppose the resulting rays are dependent. Choose a relation $\sum_\ell \beta_\ell c_\ell=0$ with some $\beta_\ell>0$ and set
\[
            t=\min_{\beta_\ell>0}\lambda_\ell/\beta_\ell.
\]
The coefficients $\lambda_\ell-t\beta_\ell$ are nonnegative, represent the same vector and include at least one zero. Deleting zeros and repeating ends with independent rays. Their number cannot exceed the dimension of the kernel.
\end{proof}

The coefficients are real. Requiring integer coefficients would fail already for a nonintegral center. What is integral is each step that we might subtract from $y$. This distinction is what allows the next comparison.

\topic{A feasible backward step}
Fix one circuit $c=c_\ell$ in Lemma~\ref{circuits}. Suppose $\lambda_\ell\ge1$. At every nonzero coordinate of $c$,
\[
         |y_i-a_i|
            =\sum_j\lambda_j |c_{ji}|
            \ge |c_i|.
\]
Consequently
\[
 \begin{aligned}
 c_i=k>0&\quad\Longrightarrow\quad y_i-k\ge a_i,\\
 c_i=-k<0&\quad\Longrightarrow\quad y_i+k\le a_i.
 \end{aligned}
\]
The changed coordinate stays between the old coordinate and the center. In particular $y-c\ge0$. Since $c$ is integral and $A_Ic=0$, this is another point of the integer fiber.

At this stage it would be insufficient to show that $\Phi(y-c)<\Phi(y)$. The integer mode minimizes
\[
          \sum_i\{\log(y_i!)-y_i\log w_i\},
\]
which differs from $\Phi$ even on integers. We need an inequality for the exact factorial changes.

\topic{The two finite differences}
Put $q_i(t)=w_i^t/t!$. At a positive circuit coordinate $c_i=k$ the change in log mass is
\[
 \begin{aligned}
 \log\frac{q_i(y_i-k)}{q_i(y_i)}
   &=\sum_{j=0}^{k-1}\log\frac{y_i-j}{w_i}\\
   &>k\log\frac{a_i}{w_i}.
 \end{aligned}
\]
The smallest numerator used here is $y_i-k+1$. It is at least $a_i+1$. This last unit supplies strictness even if the backward step lands precisely at the fitted coordinate.

At a negative circuit coordinate $c_i=-k$ the change is
\[
 \begin{aligned}
 \log\frac{q_i(y_i+k)}{q_i(y_i)}
    &=-\sum_{j=1}^k\log\frac{y_i+j}{w_i}\\
    &\ge -k\log\frac{a_i}{w_i}.
 \end{aligned}
\]
The largest numerator inside the logarithms is $y_i+k\le a_i$. Equality can occur here, for example when $k=1$ and the endpoint equals $a_i$. The minus sign reverses the bound.

The total row forces $\sum c_i=0$, so a nonzero circuit has at least one positive coordinate. Summation and Lemma~\ref{positive} now give
\[
     \log\frac{q(y-c)}{q(y)}
       >\sum_i c_i\log(a_i/w_i)=0.
\]
This contradicts maximality, including the case of a tied maximum.

\topic{Proof of Theorem C}
Every coefficient in the conformal decomposition is strictly less than one. When $v\ne0$,
\[
 \begin{aligned}
       \|y-a\|_\infty
          &\le\sum_{\ell=1}^s\lambda_\ell\|c_\ell\|_\infty\\
          &<sC_I\le rC_I.
 \end{aligned}
\]
If $v=0$ and $r>0$ the bound is immediate. For $r=0$ the affine equations determine at most one point on the face. That point is both the center and the only possible integer mode when integral. This proves Theorem C.

\lead{A coordinate refinement}
Only circuits that move the coordinate under consideration contribute to its deviation. Let $D_i$ be the maximum of $\sum_{c\in S}|c_i|$ over independent conformal families, allowing all orthants. If $D_i>0$, then
\[
                   |y_i-a_i|<D_i\le rC_I .
\]
If $D_i=0$ the coordinate is fixed. In a product of independent rank-one problems a circuit cannot meet two blocks, since its restriction to either would give a smaller support. The refinement then uses just one primitive direction per variable coordinate.

\topic{How large can the factor be?}
Consider $r+1$ cells with only a total row, total $M$ and weights $(M,1,\ldots,1)$. All circuits are differences of unit vectors. The center is
\[
 a=\left(\frac{M^2}{M+r},
          \frac{M}{M+r},\ldots,\frac{M}{M+r}\right),
\]
as is seen by making $a_i/w_i$ constant. Put $y=(M,0,\ldots,0)$. For any competitor with $k$ units outside the first cell,
\[
     \frac{q(x)}{q(y)}
       =\frac{M(M-1)\cdots(M-k+1)}{M^k}
                 \prod_{i=2}^{r+1}\frac1{x_i!}\le1 .
\]
This proves directly that $y$ is a mode. In fact every transfer of one unit ties it. Yet the first coordinate differs from the fit by
\[
                    M-\frac{M^2}{M+r}
                      =\frac{rM}{M+r}\longrightarrow r .
\]
Thus no smaller coefficient works uniformly over weights for this matrix. The weights vary with $M$ in this sharpness example. It says nothing about optimal constants when a particular weight vector is held fixed.

\topic{What accuracy is enough?}
Suppose a box of side at most one contains $a$. Expanding every coordinate interval by $rC_I$ captures every integer mode. Each expanded interval contains at most $2rC_I+2$ integers. Even if $a$ lies extremely close to a lattice hyperplane, we can keep both adjacent possibilities.

This observation changes the computational problem. We can tolerate a bounded list of boxes provided at least one contains the true center. We need no test of which rounded integer is nearest to $a$. The next chapter constructs such a list and resolves the potentially large distances between its members.

\topic{A numerical face and two circuits}
For a concrete calculation carried through the next chapters, take the three balanced layers of \see{intro} with
\[
                 (a_1,a_2,a_3)=(255,255,1).
\]
Here $a_i$ denotes the layer parameter, so the fitted cell vector $a$ has four copies of each listed value. The layer totals are $1020,1020,4$. The aggregate upper left cell is fixed at $511$ and all activities are one. The fitted table has all four entries equal within each layer.

To verify the fit, note that a within-layer displacement has signs $(+,-,-,+)$ times its upper left change. Its dot product with the four equal log counts in that layer is zero. The stationarity conditions are therefore satisfied, and strict convexity proves uniqueness. Every cell is positive, so the coordinate set contains all twelve cells.

A kernel vector is determined by three changes with sum zero. Its support includes exactly four cells for each nonzero change. A nonzero vector with only one nonzero change is impossible. A vector involving all three layers cannot be support minimal, since one may transfer between just two of them. Thus the primitive circuits are precisely the transfers of one unit between two layers, lifted to four signed cell changes in each affected layer. In particular
\[
                           r=2,\qquad C_I=1.
\]
Theorem C forces every mode to have every cell within strict distance two of its fitted count.

Because all fitted counts here are integral, the possible deviations in each upper left cell are $-1,0,1$. The sum constraint leaves only the center and the six permutations of $(1,-1,0)$. These are the seven points that a search using the exact center and strict radius would retain before comparing masses.

\lead{Seeing the strict step}
Take the candidate with upper left changes $(1,-1,0)$. In the first layer the two incremented cells now contain $256$ and the two decremented cells contain $254$. The second layer has the opposite pattern. Undoing the transfer multiplies the mass in each layer by $(256/255)^2$. In total
\[
                     \frac{q(a)}{q(x)}
                             =(256/255)^4>1.
\]
A transfer involving the third layer gains the factor $(2/1)^2$ there and $(256/255)^2$ in the other layer. Thus the center is the only mode. Even the small difference of relative masses for the wide layers is detected by exact integer products.

For an example involving two circuits, consider the feasible upper left displacement $(3,-2,-1)$. Its conformal decomposition is
\[
                2(1,-1,0)+(1,0,-1).
\]
The two coefficients are both at least one. Subtracting either transfer keeps all counts nonnegative. Subtracting the second returns the small layer to its center while leaving the second layer untouched. This illustrates why the comparison can operate one circuit at a time even when several cells have very different sizes.

\ch{Finding all modes}{Finding every integer mode}{modes}
We now assume rational weights. The proof of Theorem C gives a radius, but an algorithm still has to locate the center to bounded absolute accuracy. In a family approaching a face, an individual fitted coordinate can be arbitrarily small. A local Newton estimate with a uniform inverse derivative bound would require a separate argument.

We instead isolate real roots of several univariate polynomials. The roots on different axes need not be matched. This permits entirely rational tests after the isolation stage.

\topic{The preparation statement}
\begin{prop}\label{prepare}
For fixed $A,w$ there is a deterministic algorithm listing exactly the modes in $\soft(L)$ bit operations. The empty list certifies an empty fiber.
\end{prop}

There are three issues behind the complexity statement.
First, specialization at $b$ may change the polynomial system. Second, a bound on the algebraic degree alone does not bound the number of steps of an arbitrary elimination algorithm. Third, different real roots can be so close that separating them requires accuracy far beyond the requested width of one. We treat the issues separately.

The real feasibility tests are already complete. When $r=0$, solve a nonsingular subsystem for the unique point and check nonnegativity, the remaining equations and divisibility of each numerator by its denominator. The coefficient matrix is fixed. Its inverse has fixed rational entries. All these operations therefore have the stated cost. In the rest of the chapter $r>0$.

\topic{Integer holes}
Consider columns
\[
         (1,0)^\top,\quad(1,2)^\top,\quad(1,3)^\top
\]
and right-hand side $(1,1)^\top$. The point $(1/2,1/2,0)$ is real feasible. Even the unrestricted integer equations are soluble, for example by $(1,-1,1)$. Nevertheless a nonnegative integer point of total one chooses exactly one of the three columns. None equals the desired right-hand side.

Thus checking membership in the real cone and checking the lattice of the columns can both succeed at a hole in the nonnegative semigroup. Our procedure will test actual integer candidates. Exhausting a bounded list is conclusive because a nonempty finite fiber always has a mode.

\topic{Polynomial equations for the fit}
Use $m_0=|I|$ variables and retain $m_0-r$ independent rows $D$ of $A_I$, with corresponding right-hand side $b_D$. The remaining equations follow by real consistency. Choose integer columns $c_1,\ldots,c_r$ spanning the real kernel. Fix this basis once per face, independently of $b$.

For a column $c$ write $c=c^+-c^-$ with disjoint nonnegative parts. For a multi-index $u$ write $x^u=\prod x_i^{u_i}$. Exponentiating the stationarity equation gives
\[
          (a/w)^{c^+}=(a/w)^{c^-}.
\]
The divisions are harmless at this point because $a_i>0$. Form the polynomial
\[
        F_c(x)=w^{c^-}x^{c^+}-w^{c^+}x^{c^-}.
\]
Let $F$ consist of $Dx-b_D$ followed by all $F_{c_j}$. It has $m_0$ equations in $m_0$ variables and $F(a)=0$.

The number of variables, degrees and sets of possible monomials are bounded by the model. Clearing fixed weight denominators leaves integer coefficients of length $O(L)$. A zero margin can delete a constant term. We will never assume that this term remains present.

\topic{A nonsingular solution}
Let $C$ have columns $c_j$ and set
\[
 H_a=\operatorname{diag}(1/a_i).
\]
For each $c$ the two monomials, including their weight factors, have a common positive value $v_c$ at $a$. Differentiating them gives
\[
                DF_c(a)=v_c c^\top H_a.
\]
For example, the derivative in coordinate $i$ of the first term is $v_c c_i^+/a_i$. This formula also covers exponent zero.

\begin{lemma}\label{jac}
The square matrix $DF(a)$ is invertible.
\end{lemma}
\begin{proof}
A real vector $h$ in its kernel satisfies $Dh=0$ and hence $h=Cz$. The remaining rows imply
\[
                  C^\top H_a C z=0.
\]
Multiplying on the left by $z^\top$ yields
\[
                \sum_i (Cz)_i^2/a_i=0 .
\]
Every divisor is positive, so $h=0$. A square real matrix with trivial real kernel has nonzero determinant, also over the complex numbers.
\end{proof}

This rank argument gives no bound on the condition number. None is needed. We use nonvanishing to select a finite algebraic set, without approximating the determinant at the unknown center.

\topic{Removing singular components}
The original polynomials may have other complex solutions, including solutions with some zero coordinates. Simply eliminating from a positive-dimensional component can yield the zero ideal in a projected coordinate. We add one variable $t$ and use
\[
 \Delta(x)=\det DF(x),\qquad
 J=\langle F_1,\ldots,F_{m_0},\,t\Delta-1\rangle .
\]
The desired point lifts to $(a,1/\Delta(a))$. Conversely every complex solution has $\Delta\ne0$ and $t$ is uniquely determined by $x$.

\begin{lemma}\label{finitezeros}
The complex zero set of $J$ is finite and nonempty. For each $i$ the ideal contains a nonzero univariate polynomial in $x_i$ over $\Q$.
\end{lemma}
\begin{proof}
At a solution the augmented derivative has block form
\[
       \begin{pmatrix}
              DF&0\\
              t\,D\Delta&\Delta
       \end{pmatrix}
\]
and determinant $\Delta^2\ne0$. Every point is nonsingular of local dimension zero. An affine algebraic set has finitely many irreducible components, and a positive-dimensional component would have positive local dimension at its points. Thus only point components remain.

For clarity, over $\mathbb C$ multiply the factors $X-\xi_i$ over all solutions $\xi$ and substitute $X=x_i$. The resulting polynomial vanishes on the zero set. By the Nullstellensatz a positive power lies in the complex extension of $J$. Choose a finite representation of this power by the generators. Requiring the output to be monic in $x_i$ of that degree with all other monomials absent is a finite linear system in the multiplier coefficients and lower univariate coefficients. The system has rational data. Consistency over $\mathbb C$ implies consistency over $\Q$ by row reduction. This proves existence over the required field.
\end{proof}

The representation just used is an existence argument. We do not search for its degree by successive guesses. A terminating elimination procedure will produce a polynomial, and we will bound its work uniformly.

\topic{Eliminating after specialization}
Substitute the actual input $b$ first. For each retained coordinate $i$ order all other variables, including $t$, ahead of $x_i$ in pure lexicographic order. Run Buchberger's algorithm over $\Q$ on the augmented list. The elimination property can be seen directly here.

Take a nonzero univariate polynomial in $J$ from Lemma~\ref{finitezeros}. Its leading monomial is a power of $x_i$. Some leading monomial in the computed basis divides that power. Hence it too is a pure power of $x_i$. Every monomial involving another variable would be larger in the chosen order. The whole basis element therefore belongs to $\Q[x_i]$. Call it $P_i$. It cannot be a nonzero constant since $J$ has a solution.

A single symbolic formula obtained for a generic right-hand side could require division by a coefficient that vanishes at a particular margin. Specializing first makes a zero coefficient an ordinary branch of the algorithm. The remaining question is whether the amount of work on these branches is uniformly bounded.

\topic{A fixed elimination procedure}
Specify the following version of the basis computation.
\begin{enumerate}
\item Delete zero generators, normalize nonzero ones to be monic and keep their order. Queue each unordered pair once.
\item Remove the oldest pair. Form its $S$-polynomial by matching the least common multiple of its leading monomials and subtracting.
\item Divide by the current list in order. At each step reduce the leading term by the first applicable divisor. If none applies, move that term to the remainder.
\item Append a nonzero monic remainder and queue its pairs with the older entries. Never requeue a processed pair. Stop on an empty queue.
\end{enumerate}
The usual basis criterion applies because every pair has either reduced to zero or acquired a representation using the appended remainder. In the latter case all monomial products in the representation lie strictly below the canceled least common multiple. This is the standard $S$-polynomial criterion \cite{CLO}.

\topic{Why termination is uniform}
\begin{lemma}\label{tree}
Fix the number of generators and variables and a finite set of monomials containing the support of every initial generator. The preceding procedure has a uniform finite bound on its number of field operations and the sizes of all supports.
\end{lemma}
\begin{proof}
Make a tree of possible finite computation histories. Keep the ordered monomial supports, the pending pairs, the current dividend and remainder supports, and the position in the procedure. Coefficient values are omitted. The initial supports have finitely many possibilities.

At any one subtraction the possible output support is contained in the union of two specified finite sets of monomials. The only uncertainty is which terms cancel. Thus there are finitely many children. We may even allow some cancellation patterns that never occur, provided leading terms required to cancel do cancel.

Suppose an infinite path existed. During any one division the leading monomial of the working dividend strictly decreases whenever it is processed. Lexicographic monomial order on a fixed number of variables is a well-order, so a single division cannot go on forever.

Each nonzero remainder has leading monomial outside the current leading monomial ideal. Appending it strictly increases that ideal. An infinite sequence of append operations would violate the ascending chain condition for monomial ideals. Equivalently, the exponent vectors of the new leading monomials would form a sequence in $\N^{m_0+1}$ with no earlier vector componentwise below a later one, contradicting Dickson's lemma.

After a last append operation only finitely many pairs remain. Each is processed once with a finite division. These alternatives exhaust an infinite computation, so no infinite path exists.

A finitely branching tree of unbounded depth would have an infinite path by repeatedly choosing a child with unbounded remaining depth. Hence the history tree is finite. At each node the displayed supports give finite bounds on the elementary coefficient work for that operation. Taking maxima over the tree proves both assertions.
\end{proof}

\lead{Quantifier check}
Termination on each rational input by itself would not prove the lemma. For example, a loop that counts down a margin terminates on every input. A path in the associated abstract tree could still continue forever. The two strictly ordered quantities above rule out such a path even when its successive finite pieces come from different inputs.

\topic{Coefficient lengths}
Store a rational number as a signed numerator and positive denominator. If two such numbers have parts of at most $B_0$ bits, a product or quotient by a nonzero number uses at most $2B_0+O(1)$ bits per part. Addition uses
\[
             \frac ab+\frac cd=\frac{ad+bc}{bd}
\]
and has the same bound up to one carry. Repeating the bound $M_0$ times increases lengths by at most a constant times $2^{M_0}$.

By Lemma~\ref{tree}, $M_0$ is a model constant here. This elementary estimate is therefore adequate. We will need a different argument for the precision-dependent arithmetic of \see{arith}, where the number of operations is unbounded.

Use exact zero tests on integer numerators. Dividing by a nonzero coefficient can enlarge denominators but remains within the same bound. Clearing the constantly many denominators of each $P_i$ now gives a nonzero integer polynomial of degree $O(1)$ and coefficient length $O(L)$. Fast integer operations give total cost $\soft(L)$.

\topic{Isolating coordinate roots}
Replace the integer polynomial by its square-free part using a gcd with its derivative over $\Q$ and clearing denominators. Degrees strictly drop in the Euclidean algorithm. At fixed degree this takes a bounded number of rational operations with the same length estimate. Multiplicities disappear, but every distinct real root remains.

We use the integer polynomial bounds of Sagraloff and Mehlhorn \cite[Theorems 2 and 36]{SM}. For square-free degree $n$ and coefficient bit length $\tau$, isolation and refinement to width at most $2^{-\kappa}$ have the bound
\[
              \soft\bigl(n(n^2+n\tau+\kappa)\bigr)
\]
in the integer case. Linear polynomials can be handled by direct rational division. Here $n$ is bounded, $\tau=O(L)$ and we take $\kappa=1$. Thus all roots are covered with cost $\soft(L)$, including separation of nearby roots.

There is a small representation detail. We may round the endpoints of each interval outwards to multiples of $1/4$, increasing its length by at most $1/2$. A root of an integer polynomial $P(X)=\sum_{j=0}^n p_jX^j$ has magnitude at most
\[
             1+\max_{j<n}|p_j/p_n|.
\]
Indeed outside that radius the leading term dominates the sum of lower terms by a geometric series. The rounded endpoints use $O(L)$ bits. Rounding can merge previously separated intervals, which is harmless if each original rounded interval is kept in the list.

\topic{Boxes without root matching}
Take every Cartesian product of one retained interval per coordinate. There are at most $\prod_i\deg P_i$ such boxes. At least one contains $a$, since each $a_i$ is a real root of its own polynomial. Coordinates in some other product may come from mutually inconsistent solutions.

Expand each side by $rC_I$ at each end. If its original endpoints were $l_i,h_i$, enumerate
\[
   \max(0,\ceil{l_i-rC_I})\le x_i
       \le\min(N,\floor{h_i+rC_I}).
\]
Empty intervals contribute no candidates. Every remaining side contains at most $2rC_I+2$ integers. Test $Ax=b$ on the restored vectors and remove duplicates. By Theorem C the resulting list contains every mode.

\lead{An algebraic example}
For a two-by-two table with both first margins $h$, total $2h$ and odds four, the positive equation is
\[
                       t^2=4(h-t)^2.
\]
The two algebraic solutions are $2h/3$ and $2h$. The latter is farther than any fixed radius from the feasible interval as $h$ grows. A coordinate list for a complementary cell likewise includes $-h$. Pairing $2h/3$ with $-h$ does not even respect the margin equation. The box procedure tests both failures by integer comparisons.

\topic{Certifying a candidate locally}
The previous example might suggest that every spurious box is far outside the feasible set. We make no such assumption. Comparing $q$ at two widely separated candidates by expanding the factorial quotient could take time proportional to $N$. Instead we use fixed moves.

For integer vectors write $u\sqsubseteq v$ if their signs are compatible and $|u_i|\le |v_i|$ for every coordinate. Let $\mathcal G$ consist of the minimal nonzero elements of $\ker_{\Z} A_I$ in this order. In each closed orthant, absolute values reduce the order to the coordinate order on $\N^{m_0}$. Dickson's lemma implies finiteness.

For an explicit finite construction, subdivide each sign cone of the full kernel lattice as in \see{fan}. In a unimodular cone an integer vector is a sum of primitive generators without cancellation. A minimal nonzero vector must be a single generator. Collect the generators of all cones and discard those strictly dominating another. This gives exactly $\mathcal G$. The construction depends on the matrix alone and does not use the mode.

\begin{lemma}\label{graver}
A feasible $x$ is a mode if and only if $q(x+g)\le q(x)$ for every $g\in\mathcal G$ with $x+g\ge0$.
\end{lemma}
\begin{proof}
Necessity is immediate. For sufficiency suppose $y$ strictly improves $x$. Write
\[
                      y-x=g_1+\cdots+g_t
\]
as a conformal sum of minimal moves. To obtain this decomposition choose a minimal nonzero move below the remaining displacement, subtract it and repeat. The integer one-norm decreases strictly. Each $x+g_j$ lies coordinatewise between $x$ and $y$ and is feasible.

Write $F_i(n)=\log(n!)-n\log w_i$. Its forward differences $\log((n+1)/w_i)$ increase with $n$. Its cost for a downward step is $-\log(n/w_i)$, which increases as the starting point decreases. In either direction a succession of same-sign steps costs at least the sum of the costs computed separately from the original starting point. Summing over coordinates gives
\[
 \begin{aligned}
  -\log q(y)+\log q(x)
    &\ge \sum_{j=1}^t
       \log\frac{q(x)}{q(x+g_j)} .
 \end{aligned}
\]
The left side is negative, so some individual summand is negative. This contradicts the tests.
\end{proof}

\fig{\begin{tikzpicture}[scale=.64]
\draw[sea,fill=sea!7] (1,1) rectangle (5,5);
\draw[->] (0,0)--(6.3,0) node[right] {$x_1$};
\draw[->] (0,0)--(0,6.3) node[above] {$x_2$};
\draw[gray] (0,6)--(6,0);
\foreach \i in {0,...,6}{\fill[navy] (\i,6-\i) circle (2pt);}
\fill[sea] (3,3) circle (4pt);
\draw[rust,very thick,->] (2,4.25)--(2.85,3.4);
\draw[rust,very thick,->] (4.25,2)--(3.4,2.85);
\node[anchor=west] at (3.4,5.65) {$a=(3,3)$};
\end{tikzpicture}}{Two equal weights and total six. The illustrated box has extra slack. The adjacent points $(2,4)$ and $(4,2)$ improve toward the center by a factor $4/3$.}

\topic{Finishing the preparation proof}
The comparison just proved uses logarithms only for analysis. For a positive entry $g_i=k$ the exact factor in $q(x+g)/q(x)$ is
\[
              w_i^k\big/\prod_{j=1}^k(x_i+j).
\]
For $g_i=-k$ the factor is
\[
              w_i^{-k}\prod_{j=0}^{k-1}(x_i-j).
\]
Feasibility is checked first, so these are positive rationals. The move and its length are fixed. Clear the denominator and compare integers of $O(L)$ bits. Equality is allowed, preserving all ties.

There are constantly many candidate points and moves. Lemma~\ref{graver} eliminates precisely the nonmodes among feasible candidates. If the fiber were nonempty a maximum would exist by finiteness, and its containing box would have survived the earlier tests. Thus an empty output certifies emptiness. Adding the costs of face selection, elimination, isolation, enumeration and certification proves Proposition~\ref{prepare}.

\topic{A complete elimination in one coordinate}
It is useful to see all the steps of a nontrivial algebraic branch calculation. Take equal first margins $h=6$, total $12$, weight two on the upper left cell and unit weights elsewhere. The affine equations reduce the table to
\[
                   (t,6-t,6-t,t).
\]
The primitive direction in these coordinates is $(1,-1,-1,1)$. The binomial equation becomes
\[
                 F(t)=t^2-2(6-t)^2=0.
\]
It has derivative $24-2t$. The only possible singular value $12$ is not a root. In the system augmented by $u(24-2t)-1$ each root lifts uniquely.

The roots satisfy $12-6\sqrt2\in(3,4)$ and $12+6\sqrt2\in(20,21)$. These intervals can be checked with integer arithmetic. At $3,4,20,21$ the polynomial has values $-9,8,8,-9$, respectively. After expanding the closed interval $[3,4]$ by the radius one, the possible feasible first coordinates are $2,3,4,5$. The large branch may be removed by the total bound alone.

The one-step mass ratio is
\[
                \frac{q(t+1)}{q(t)}
                    =2\left(\frac{6-t}{t+1}\right)^2.
\]
At the four candidates this gives $32/9,9/8,8/25,1/18$. Thus the first two fail a forward test. The last candidate fails a backward test, since its predecessor has larger mass. At $t=4$ neither direction improves and the mode is certified. The exact fit lies below four. No comparison between an algebraic root and a rounding boundary was used.

\topic{Candidate size in the three-layer table}
In the numerical example of \see{prox} each layer has both margins equal to twice its parameter. Let the upper left counts be $t_i$ and abbreviate the parameters by $a_i$. The two stationarity equations for transfers from layer three to layers one and two can be written
\[
  t_i^2(2a_3-t_3)^2
       =(2a_i-t_i)^2t_3^2,\qquad i=1,2.
\]
The linear equation is $\sum_i t_i=511$. Positivity of all cells lets us take the positive square roots in this particular example. Cross multiplication then gives $a_3t_i=a_i t_3$. The sum fixes $t_3=1$ and $t_1=t_2=255$.

The simplification uses equality of opposite cells. The general algorithm can keep the squared equations. Inverting the determinant preserves the fit in either description.

For illustration, suppose the intervals containing the desired upper left counts are centered at the fitted integers with radius $1/4$. Expanding by two permits deviations in $\{-2,-1,0,1,2\}$. The third layer's nonnegativity reduces its possible changes to $\{-1,0,1\}$. For change zero in the third layer there are five opposite pairs in the first two layers. For change $1$ there are four pairs summing to $-1$, and for change $-1$ four pairs summing to one. The expanded box thus leaves thirteen feasible points when the other entries are reconstructed from the margins.

This number is larger than the seven obtained from exact strict proximity. The discrepancy is intentional. For example a displacement $(2,-1,-1)$ can be reduced toward the center by a single unit transfer. Each wider layer gains mass when its absolute deviation decreases. All the noncentral candidates have at least one positive and one negative deviation, so such a transfer is always available. A wider certified interval incurred only a bounded amount of additional local work.

\ch{A common fan}{A common unimodular fan}{fan}
Fix one of the possible real faces. In this and the subsequent chapters $d=r>0$ denotes its kernel dimension. The point $y$ supplied by \see{modes} will serve as the origin for sampling. The fan itself can be constructed before $y$ is known.

We need three properties simultaneously. A lattice point in each cone should have a unique tuple of nonnegative integer coordinates. The generators of a cone should move each original cell in compatible directions. Finally the number of cones containing a point should be readable from the zero pattern of its tuple. The third property is used when a point is known only to limited precision.

\topic{Coordinates of the full lattice}
Put $\Lambda=\{h\in\Z^{m_0}:A_Ih=0\}$. Integer row and column transformations in Smith normal form give unimodular matrices $P,Q$ such that
\[
                   PA_IQ=(D\ \ 0)
\]
after zero rows are suppressed, where $D$ is a nonsingular diagonal block. For $h=Qv$ integral, $v$ is integral as well. The equation is exactly that the first $m_0-d$ coordinates of $v$ vanish. Thus the last $d$ columns of $Q$ give a matrix $B$ with
\[
                     B\Z^d=\Lambda.
\]
The map is injective over $\R$ as well as over $\Z$.

A basis of the real kernel made up of integer vectors can miss lattice points. For the total row on three cells take
\[
                 b_1=(1,0,-1),\quad b_2=(0,1,-1).
\]
The pair $b_1+b_2,b_1-b_2$ spans the same plane. Its integer combinations have first two coordinates of equal parity. Starting from $(0,0,1)$ one could never reach $(1,0,0)$ with these coordinates. Distinct missing residue classes cannot be repaired by accepting more frequently on the represented points.

\topic{Sign regions}
For row $B_i$ of $B$, the sign of $B_i z$ records whether the displacement increases, decreases or leaves cell $i$ unchanged. Discard rows identically zero when forming the hyperplane arrangement
\[
                         B_i z=0 .
\]
Use the closures of the full-dimensional regions and all their faces. Each closed region is specified by a choice of inequalities $\sigma_i B_i z\ge0$ with $\sigma_i\in\{-1,1\}$.

Two such regions meet by setting to zero all forms on which their signs disagree. Each of these equalities defines a supporting face in either region. Their intersection is again a face. Adding all lower faces therefore gives a fan, meaning a collection closed under taking faces in which every pair meets in a face of each.

\begin{lemma}
The fan is finite, rational, complete and pointed. Each of its cones consists of pairwise sign-compatible displacements in the original cells.
\end{lemma}
\begin{proof}
There are finitely many integer forms and sign assignments. Any point on the hyperplanes is a limit of points outside their finite union. A subsequence has constant signs, so the point lies in the corresponding closed region. This gives completeness.

If both $z$ and $-z$ belong to a region, every form must vanish at $z$. The injectivity of $B$ implies $z=0$. The assertion about signs follows directly from the defining inequalities, with zero compatible with either sign.
\end{proof}

\topic{A compatible triangulation}
We explain one construction, since independently triangulating each closed cone can make its boundary inconsistent with a neighbor. For every nonzero face $F$ choose one rational ray in its relative interior. The sum of the primitive extreme generators works. Any proper supporting inequality is strict on at least one of them and weak on the others.

Process faces in increasing dimension. A ray needs no subdivision. When the proper faces of $F$ have already been triangulated, cone their boundary triangulation from the selected interior ray. More explicitly, adjoin the ray to every maximal simplex of every facet of $F$.

To see why this works, intersect $F$ with a positive level set of a linear functional strictly positive away from the origin. On a sign cone one may take $\sum_i\sigma_i B_i z$. It equals $\|Bz\|_1$ there, so the slice at one is compact. The chosen ray gives an interior point of the slice. Every other point lies on a unique segment from that point to the boundary, extended until first exit. Coning the boundary simplices therefore covers the slice and gives intersections along common faces.

Taking positive multiples restores the cone. Since the triangulation of a proper face was fixed before extending either neighbor, the two restrictions coincide. Every maximal cone now has $d$ linearly independent primitive lattice generators. Their determinant may still have magnitude greater than one.

\topic{Index and a missing point}
Let $U=(u_1,\ldots,u_d)$ be the primitive generator matrix of a maximal simplicial cone. Its index is
\[
                  \mu(U)=|\det U| .
\]
This is the index of $U\Z^d$ in $\Z^d$, as follows by integer diagonalization. Representatives for the quotient are the lattice points in the half-open parallelepiped
\[
           \Pi_U=\{U\alpha:0\le\alpha_i<1\}.
\]
Indeed, given an integer $z$, subtract $U\floor{U^{-1}z}$ with the floor applied componentwise. The result is integral and in $\Pi_U$. Two representatives in the same class have coordinate vectors differing by an integer vector in $(-1,1)^d$, hence coincide.

For example take $u_1=(1,0)$ and $u_2=(1,2)$. The integer point $(1,1)$ uses coordinates $(1/2,1/2)$. Inserting its ray gives two cones of determinant one. The higher-dimensional procedure must also handle points lying in a proper face.

\topic{A simultaneous star subdivision}
Choose a maximal cone of largest index $M>1$. Take a nonzero lattice point $p=U\alpha$ in $\Pi_U$ and divide by the gcd $t$ of its coordinates to obtain the primitive vector $v=p/t$. Put
\[
       S=\{i:\alpha_i>0\},\qquad
       \beta_i=\alpha_i/t\quad(i\in S).
\]
Then $0<\beta_i<1$ and $v$ lies in the relative interior of the face generated by $u_i$, $i\in S$. Call it $F$. At least two coefficients are positive, since a primitive ray has no lattice point strictly between zero and its generator.

In every maximal cone containing $F$, retain its other generators and replace one generator of $F$ by $v$, making one child for each possible replacement. The primitive generators along $F$ are the same in every parent. In particular the numbers $\beta_i$ used by this operation are identical on both sides of any shared face.

\begin{lemma}\label{star}
The replacement is a complete simplicial fan subdivision. For a parent $U'$ and a replaced generator $u_i$ its child's index is $\beta_i\mu(U')$.
\end{lemma}
\begin{proof}
Write a point of the parent in nonnegative real coordinates $a_j$. Choose a minimizing index in
\[
                     \lambda=\min_{i\in S} a_i/\beta_i .
\]
Subtracting $\lambda v$ leaves nonnegative coefficients with at least that chosen coordinate zero. Thus the original point is in the corresponding child. Ties between minimizing indices put it on the common face of their children. This also describes the entire intersection of two children.

A face containing $F$ inherits the same minimum rule. On a face missing any generator from $F$, one of the numerators is zero throughout and the face remains unsplit. Consequently the change agrees on every intersection with a neighbor.

Expand the determinant along the replaced column $v=\sum_{j\in S}\beta_j u_j$. All terms except the one for $i$ vanish by repetition of columns. The remaining determinant has magnitude $\beta_i\mu(U')$, a positive integer. This also proves independence in each child.
\end{proof}

\topic{Termination and integral coordinates}
Order the pair
\[
        (\text{largest index},\
            \text{number attaining it})
\]
lexicographically. Every affected cone is replaced by children of strictly smaller index. At least one cone of largest index is affected. No new cone of that index is created. Thus the pair strictly decreases, and the process stops with largest index one.

In the final fan write $C_j=U_j\R_{\ge0}^d$ for the maximal cones, $1\le j\le J$. Since $U_j^{-1}$ is integral,
\[
       C_j\cap\Z^d=U_j\N^d,\qquad
       k=U_j^{-1}z .
\]
Every lattice point of a labeled cone has a unique such tuple. All subdivisions stayed inside the original sign cones. Hence the original-cell directions $g_{ji}=BU_je_i$ are pairwise conformal within a label.

All these constructions are finite and effective. For instance a parallelepiped can be searched inside the coordinate bounds given by sums of absolute generator entries. These bounds may be expensive functions of the fixed matrix. They have no dependence on the observed counts.

\topic{Which labels contain a point?}\label{sec:labels}
For $z=U_j k$ write $S(k)=\{i:k_i>0\}$. The minimal face in $C_j$ containing $z$ is
\[
       F_j(k)=\operatorname{cone}
                     \{U_je_i:i\in S(k)\}.
\]
We include the zero cone when the set is empty. For any other maximal cone $C_h$, the intersection $C_j\cap C_h$ is a face. If it contains $z$, it must contain the minimal face of $z$ in $C_j$. Conversely containment of that face suffices. We have proved
\[
        m(z)=\#\{h:F_j(k)\subseteq C_h\}.
\]
For each $j$ and each of the $2^d$ possible patterns this is a fixed integer. It is computable by checking the signs of coordinates of the indicated generators in every other cone.

With a mere covering by closed cones another cone might cut through the interior of $C_j$. Then membership in that cone could change with all coordinates positive. The zero-pattern rule would fail, and the later probability estimate would miss such changes.

\topic{The fan in the running example}
In the three-layer coordinates the forms are, up to signs and repetition,
\[
                           u,\ v,\ u+v.
\]
Each consecutive pair of rays from \see{picture} has determinant one in cyclic order. No further refinement is needed. The multiplicity at the origin is six, on an open ray two and in an open sector one.

\fig{\begin{tikzpicture}[scale=.51]
\fill[sea!15] (0,0)--(3,0)--(3,-3)--cycle;
\foreach \x/\y in {3/0,0/3,-3/3,-3/0,0/-3,3/-3}
\draw[navy,->,thick] (0,0)--(\x,\y);
\foreach \x/\y/\k in {0/0/6,2/0/2,2/-1/1}
\node[fill=white,inner sep=1pt,text=rust] at (\x,\y) {\k};
\begin{scope}[xshift=5cm,yshift=-2cm]
\draw[step=1cm,gray!45] (0,0) grid (6,4);
\fill[sea!22] (0,0) rectangle (2,2);
\draw[sea,very thick] (0,0) rectangle (2,2);
\draw[navy,thick] (0,0) rectangle (6,4) (0,2)--(6,2) (2,0)--(2,4) (4,0)--(4,4);
\draw[rust,thick] (0,1)--(2,1) (1,0)--(1,2);
\node at (3,-.7) {$k_1$};
\node at (-.6,2) {$k_2$};
\end{scope}
\end{tikzpicture}}{Left, multiplicities in the six-cone fan. Right, blocks in the coordinates of the shaded cone. One bit per axis splits the first block into four rectangles. Each drawn square represents a range of integer addresses.}

The same coordinates will serve for every subsequent step. In particular, for generators $(1,-1),(1,0)$ the axes touch different collections of layers. The distinction determines the widths and later determines which factorials must be expanded together.

\topic{An insertion shared by two cones}
The running table already has determinant-one sectors. To see the extra step needed for a more general matrix, consider the following local configuration in three lattice coordinates:
\[
 \begin{aligned}
 u_1&=(1,0,0),&u_2&=(1,2,0),\\
 u_3&=(0,0,1),&u_4&=(0,0,-1).
 \end{aligned}
\]
Take the cone spanned by $u_1,u_2,u_3$ and its neighbor spanned by $u_1,u_2,u_4$. Both have index two. Their intersection is the two-dimensional face spanned by $u_1,u_2$. The point $v=(1,1,0)$ is the half-sum of those two generators.

Subdividing the upper cone alone leaves the lower cone with its old two-dimensional face. The new upper child generated by $u_1,v,u_3$ then meets the lower cone in the sector generated by $u_1,v$. This sector has dimension two but is a proper subset of the old two-dimensional face. It cannot be a face of the lower cone. In particular $v$ is now a ray on one side and an interior point of a two-dimensional face on the other.

The simultaneous replacement makes four children, obtained by choosing one of the pairs
\[
                         (u_1,v),\quad(v,u_2)
\]
and one of $u_3,u_4$. All determinants have magnitude one. At a point of the open ray through $v$, all four local labels are present. On either adjacent open two-dimensional sector precisely two of these labels are present. This example explains why the multiplicity table must be constructed after all shared subdivisions.

\topic{Recovering a tuple}
For our three-layer sector let
\[
             U=\begin{pmatrix}1&1\\-1&0\end{pmatrix},
           \qquad U^{-1}=\begin{pmatrix}0&-1\\1&1\end{pmatrix}.
\]
The conditions on a displacement $(u,v)$ are $v\le0$ and $u+v\ge0$. The tuple is $(-v,u+v)$. For the displacement $(3,-2)$ the tuple is $(2,1)$ and the label is unique. The displacement $(2,-2)$ has tuple $(2,0)$ and the diagonal is shared with a neighbor. Reducing the first tuple's second coordinate by one has changed the multiplicity as well as the mass.

Knowing $k_2$ fixes the third layer through $t_3=1-k_2$, even if many digits of $k_1$ are unknown. We can thus test an interval of diagonal moves at once.

\ch{Directional scales}{Directional scales and rejection bounds}{scales}
We have a mode and finitely many compatible coordinate systems. We next choose widths without searching along any ray. Every width must accomplish three tasks. It must be long enough that one block of travel costs at least a factor two in mass. It must be short enough that the product of widths is controlled by the target mass. Finally it must keep every affected cell displacement within the range of the arithmetic in \see{arith}.

\topic{One direction at a time}
Take any oriented generator $g=BU_je_i$ and put
\[
 G=\max_{j,i}\|BU_je_i\|_\infty\ge1,\qquad
 M=\min_{h:g_h\ne0}(y_h+1).
\]
Here $h$ indexes original cells. Cells untouched by $g$ do not enter this minimum. Let
\[
   b_g=\min_{g_h<0}\floor{y_h/|g_h|}.
\]
There is a decreasing cell by the total equation. The feasible points on the ray are exactly the integers $0\le k\le b_g$. Define
\[
       r_g(k)=q(y+kg)/q(y)
\]
there and extend by zero for larger integers. Write $\rho=r_g(1)$ with this convention. The mode property gives $0\le\rho\le1$.

We first define the scale and then derive constants which work for it. Take
\[
 \begin{aligned}
 T&=2^{\floor{(\log_2 M)/2}},\\
 u&=1-\rho+1/T,\\
 s&=2^{\ceil{\log_2\max(1,1/u)}},\\
 n&=D_0s .
 \end{aligned}
\]
The multiplier $D_0$ will be a fixed power of two. In particular $s=1$ on a blocked ray and $s=T$ when $\rho=1$. A tied neighbor creates no singular division.

\topic{Width computation in bits}
We have
\[
              T\le\sqrt M<2T .
\]
The exponent for $T$ is half the position of the leading one of $M$, rounded down and counting positions from zero. If $b_g\ge1$, compute $\rho$ by the fixed products at the end of \see{modes}. Otherwise set it to zero. All operands have $O(L)$ bits.

To round a ratio $P/Q>1$ to a power of two, put $e=\bits(P)-\bits(Q)$, where $\bits$ is the positive binary length. Then
\[
                  2^{e-1}<P/Q<2^{e+1}.
\]
Compare $P$ with $2^e Q$. A single comparison decides between $2^e$ and $2^{e+1}$, including equality. Applying this to $1/u$ when $u<1$ computes the width in $\soft(L)$ time with no log or square-root evaluation.

Since $1/u\le T$ and $T$ itself is a power of two,
\[
                   1\le s\le T,\qquad n\le D_0\sqrt M.
\]
This last bound will later control the arithmetic for all original cells touched by the direction.

\topic{The first difference of the loss}
Temporarily assume $b_g\ge1$. Put
\[
  f(k)=-\log r_g(k),\qquad a_g=-\log\rho,\]and\[
  D(t)=f(t+1)-f(t)
\]
for feasible arguments. Thus $D(0)=a_g\ge0$. For an increasing cell $g_h=b>0$, its contribution to $D(t)$ is
\[
          \sum_{\ell=1}^b\log\frac{y_h+tb+\ell}{w_h}.
\]
Subtracting the contribution at zero gives
\[
           \sum_{\ell=1}^b
                 \log\left(1+\frac{tb}{y_h+\ell}\right).
\]
For a decreasing cell $g_h=-b$, one instead obtains
\[
           \sum_{\ell=0}^{b-1}
              -\log\left(1-\frac{tb}{y_h-\ell}\right).
\]
Every denominator is positive. In the last expression $y_h-tb-\ell\ge1$ follows from feasibility of step $t+1$. In particular the displayed logarithms are used only on their proper domains.

Each summand increases with $t$. Thus $D(t)$ is nondecreasing, $f$ is discretely convex, and $r_g$ is nonincreasing. We also need numerical bounds on the rate of increase.

\topic{A lower bound from a single cell}
Choose a changing cell attaining $y_h+1=M$. If it increases, the summand with $\ell=1$ alone gives
\[
 \log(1+tb/M)\ge \frac{tb}{M+tb}
                         \ge\frac{t}{M+Gt}.
\]
The first inequality follows by integrating $1/(1+x)$ from zero to $tb/M$ and using its smallest value. If the cell decreases, take $\ell=0$ and use
\[
        -\log(1-tb/y_h)\ge tb/y_h
                                 \ge t/(M+Gt).
\]
Again the integral formula proves the inequality. All other terms are nonnegative. Summing the estimates for $0\le t<k$ yields
\begin{equation}\label{lowf}
 f(k)\ge a_g k+\frac{k(k-1)}{2(M+Gk)}.
\end{equation}
The bound holds throughout the feasible interval. It is intentionally weak for $k$ near the end of a decreasing cell. A lower bound for the loss is enough to bound the mass above.

\topic{An upper bound near the origin}
For $M\ge4G$ and $0\le k\le M/(4G)$ all steps through $k$ are feasible. Indeed every changing cell has at least $M-1$ initial units and loses at most $M/4$.

In the increasing case, $\log(1+x)\le x$ bounds a summand by $Gt/M$. In the decreasing case,
\[
       y_h-\ell\ge M-G\ge3M/4,
         \qquad \frac{tb}{y_h-\ell}\le1/3.
\]
Using $-\log(1-x)\le2x$ for $0\le x\le1/2$ bounds each such term by $4Gt/M$. There are at most $mG$ terms altogether. Thus
\[
        0\le D(t)-a_g\le 4mG^2t/M .
\]
Summing as before gives
\begin{equation}\label{highf}
            f(k)\le a_g k+2mG^2 k(k-1)/M.
\end{equation}
Only this upper bound uses a restriction on the distance traveled. In particular we will use it on a short initial segment and will never extrapolate it to the geometric tail.

\topic{Choosing the common multiplier}
We give explicit conservative constants to make the dependence of later refinements clear. Choose $D_0$ to be the least power of two at least $32(G+1)$. We claim
\[
                        r_g(n)\le1/2.
\]
If $n>b_g$, this holds by the zero extension. Assume $n\le b_g$, so $\rho>0$. From the definition $su\ge1$. At least one of
\[
               s(1-\rho)\ge1/2,\qquad s/T\ge1/2
\]
holds. The first implies $a_g n\ge D_0/2$ by $-\log\rho\ge1-\rho$. Equation~\eqref{lowf} then gives the claim.

In the second case $s\ge T/2>\sqrt M/4$. Thus $M\le16 n^2/D_0^2$ and $n\ge D_0\ge2$. The curvature term satisfies
\[
 \begin{aligned}
 \frac{n(n-1)}{2(M+Gn)}
 &\ge \frac1{4(M/n^2+G/n)}\\
 &\ge \frac1{4(16/D_0^2+G/D_0)}
       >\log 2 .
 \end{aligned}
\]
This covers even a tie, for which the linear term vanishes. The proof does not compare a mass close to $1/2$ numerically with that threshold.

\topic{All subsequent blocks}
For $t+n\le b_g$ monotonicity of $D$ implies
\[
 f(t+n)-f(t)=\sum_{\ell=0}^{n-1} D(t+\ell)
                     \ge\sum_{\ell=0}^{n-1}D(\ell)=f(n).
\]
If $k=qn+a'$ with $0\le a'<n$, apply this inequality successively to the first $q$ full blocks and use monotonicity on the remainder. Whenever $k$ is feasible and $q>0$ this gives $f(k)\ge q\log2$. For $q=0$ use $r_g(k)\le1$. Beyond the feasible interval the mass is zero. Thus in every case
\begin{equation}\label{axisupper}
            r_g(k)\le 2^{-\floor{k/n}}\qquad(k\in\N).
\end{equation}
If the first block already contains the whole support, only the bound by one is used inside that block. The envelope still assigns positive mass to infinitely many other blocks. The next estimates show that the resulting amount of wasted mass is bounded relative to the target.

\topic{Finding a substantial initial segment}
Set
\[
                   \eta=\frac1{16mG^2},\qquad
                   l=\floor{\eta s}.
\]
We show $r_g(k)\ge1/2$ for $0\le k\le l$. If $l=0$, only $r_g(0)=1$ is required. This case covers every blocked direction.

Otherwise $s\ge1/\eta\ge16$. Minimality of the rounded power gives $su<2$. Hence
\[
              1-\rho<2/s\le1/8,\qquad
              a_g\le2(1-\rho)<4/s.
\]
Moreover $M\ge s^2\ge4G$, and $k\le\eta s\le M/(4G)$. We may use \eqref{highf}. Its two terms give
\[
            f(k)\le 4\eta+2mG^2\eta^2<\log 2 .
\]
In particular all the points in question are feasible. The same $\eta$ works for all orientations and all faces if we take $G$ to be their common maximum.

\begin{prop}\label{widths}
Each direction admits a computed power-of-two width $n=D_0s\le D_0\sqrt M$ satisfying \eqref{axisupper}. Its first $\floor{\eta s}+1$ points starting at the mode have relative mass at least $1/2$. All widths together cost $\soft(L)$ bit operations.
\end{prop}

\topic{How the two scales appear in a strip}
For the running example take $a_1=a_2=h$ and $a_3=b_*\ge1$. Moving by one in either sign in a balanced layer with parameter $a$ gives ratio $(a/(a+1))^2$. The diagonal transfer changes two wide layers and has
\[
             \rho_{\rm diag}=(h/(h+1))^4,
               \qquad M_{\rm diag}=h+1.
\]
Consequently $1-\rho_{\rm diag}\le4/(h+1)$, and $1/T$ is of order $1/\sqrt{h+1}$. The preliminary scale is comparable to $\sqrt{h+1}$.

For the horizontal direction the two changing layers instead give
\[
 \rho_{\rm hor}=\left(\frac{h}{h+1}
                        \frac{b_*}{b_*+1}\right)^2,
 \qquad M_{\rm hor}=1+\min(h,b_*).
\]
With $b_*=1$ the preliminary scale is one, since $T=1$. This scale remains bounded even as the diagonal scale increases. If $b_*=0$ we remove the zero layer before constructing the fan and work in one dimension.

The actual multiplier in Proposition~\ref{widths} is deliberately conservative. It differs from the half-height search of the rank-two experiment and the multiplier eight of the rank-three check.

\topic{Combining directions without cancellation}
Fix a label and abbreviate $g_i=BU_je_i$. Write
\[
             R_j(k)=R(U_jk).
\]
The set of feasible $k$ is downward closed in $\N^d$. To check this, consider each original cell. If all the generator entries there are nonnegative, every tuple keeps the cell nonnegative. If they are nonpositive, reducing any coordinate can only increase the cell. Both arguments include unchanged cells.

For feasible $k$ the nonzero vectors $k_i g_i$ are conformal within the cone. Apply the same finite-difference inequality as in Lemma~\ref{graver}, now with starting point $y$. It gives
\[
 -\log R_j(k)\ge\sum_i-\log r_{g_i}(k_i).
\]
Each separate endpoint is feasible by downward closure. Exponentiating and using zero extension outside the support proves
\begin{equation}\label{product}
        R_j(k)\le\prod_i r_{g_i}(k_i)
            \le 2^{-\sum_i\floor{k_i/n_{ji}}}.
\end{equation}
The product inequality has only one useful direction here. Lower bounds on individual axis masses cannot simply be multiplied to obtain a lower bound in the interior.

\topic{A simplex for the reverse estimate}
For clarity extend the integer negative log mass to the nonnegative real orthant. On each unit interval interpolate the values
\[
                   \log(n!)-n\log w_h
\]
linearly in the corresponding cell. The slopes are the increasing forward differences already used. The sum of these interpolants, denoted by $\Psi$, is convex and agrees exactly with $-\log q$ at lattice points.

For the chosen label put $l_i=\floor{\eta s_i}$ and consider the convex hull of
\[
                         y,\quad y+l_i g_i\quad(1\le i\le d).
\]
All vertices are feasible and their values of $\Psi$ are at most $\Psi(y)+\log2$ by Proposition~\ref{widths}. Convexity bounds $\Psi$ by this same quantity throughout the hull. At every integer point of the hull we conclude that the relative mass is at least $1/2$.

This argument uses the convex extension only between endpoints. In particular it does not replace $\Psi$ by the smooth center objective, which could change the endpoint comparison.

\topic{Keeping short axes in the count}
Consider the integer box
\[
             0\le k_i\le \floor{l_i/d}.
\]
If $l_i=0$ we require $k_i=0$ and omit its ratio below. For the remaining indices,
\[
                 \sum_{i:l_i>0} k_i/l_i\le1.
\]
These numbers are the coefficients of the noncentral vertices in a convex combination. The unused coefficient is assigned to $y$. Thus every such tuple lies in the preceding simplex after the coordinate map.

The number of choices on axis $i$ is
\[
       1+\floor{\floor{\eta s_i}/d}
       =1+\floor{\eta s_i/d}\ \ge\ \eta s_i/d .
\]
This calculation keeps a factor one even when the interval has zero geometric length. A continuous volume estimate would vanish in that event.

Distinct tuples in one cone map to distinct points. Hence with $V_j=\prod_i n_{ji}$,
\begin{equation}\label{boxmass}
       Z\ge \tfrac12\left(\frac{\eta}{dD_0}\right)^d V_j .
\end{equation}
The estimate is for each cone individually. The central point may have been counted in all their boxes, so we do not add the lower bounds as if the boxes were disjoint.

\topic{Proposal mass and entropy}
One coordinate of the geometric envelope has total mass
\[
           \sum_{k\ge0}2^{-\floor{k/n}}
               =n\sum_{t\ge0}2^{-t}=2n .
\]
Using the product form, the labeled mass is $W=2^d\sum_j V_j$. Put
\[
       C_1=2(dD_0/\eta)^d,\qquad C=2^d J C_1 .
\]
Equation~\eqref{boxmass} gives
\[
              V_j\le C_1 Z,\qquad Z\le W\le C Z .
\]
The middle inequality follows by summing the dominating masses, with at least one label at each point. With finitely many possible faces the constants can be replaced by their maxima over positive dimensions.

Finally the most probable output has probability $1/Z$. Every possible output therefore has information content at least $\log_2 Z$. Taking expectations gives
\begin{equation}\label{address}
              \log_2 V_j\le H+\log_2 C_1 .
\end{equation}
This is a bound on every complete address, even in a rarely chosen cone. It allows one such address to be completed on success. The rest of the proof will show that the expected number of bits spent before that completion stays bounded.

\topic{All six widths for the numerical table}
Continue with the table $(255,255,1)$ and unit weights. The lifted primitive directions have largest entry magnitude $G=1$, hence $D_0=64$. In the diagonal direction transferring one unit between the two large layers,
\[
              M=256,\qquad T=16,\qquad
                    \rho=(255/256)^4 .
\]
To determine $s$ without a decimal approximation use
\[
               0<1-(255/256)^4<4/256 .
\]
This follows by factoring $1-x^4=(1-x)(1+x+x^2+x^3)$ for $x=255/256$. Therefore
\[
          1/16<u<1/16+1/64=5/64 .
\]
The inverse $1/u$ lies strictly between $64/5$ and $16$. The smallest admissible power is $16$ and the full width is $1024$.

For the transfer between either large layer and the small layer,
\[
             M=2,\quad T=1,\quad
                    \rho=(255/256)^2/4 .
\]
Thus $u>1$, giving $s=1$ and $n=64$. By symmetry the two diagonal rays have width $1024$ and the four remaining rays have width $64$. The values are deliberately larger than necessary on this finite example. In particular the small layer permits only a single step starting at the mode.

\topic{Normalization without a mass sum}
Every diagonal ray occurs in two sectors and no sector has both diagonal rays. Four labels therefore have $V_j=1024\cdot64=65536$ and the remaining two have $V_j=64^2=4096$. Consequently
\[
 \begin{aligned}
    \sum_j V_j&=4\cdot65536+2\cdot4096\\
               &=270336,\\
    W&=4\cdot270336=1081344.
 \end{aligned}
\]
The four larger labels each have probability $8/33$ and the two smaller labels each have probability $1/66$. These add to one. Drawing one of the larger sectors then choosing block $(0,0)$ and prescribing one specific address has probability
\[
             \frac8{33}\,\frac14\,\frac1{65536}
                      =\frac1{1081344}.
\]
For a smaller sector the corresponding product is
\[
             \frac1{66}\,\frac14\,\frac1{4096}
                      =\frac1{1081344}.
\]
Thus all first-block labeled points have equal proposal mass even though the address lengths of the two kinds of label differ by four bits.

\topic{A sharper check on the example}
We can verify the order of the target mass independently for this whole family. For the two large layers of parameter $h$ write
\[
       F_h(k)=\prod_{\ell=1}^{|k|}
                \left(\frac{h-\ell+1}{h+\ell}\right)^2
\]
for $|k|\le h$ and zero elsewhere. This is the relative mass of one layer. If the small layer has parameter one, relative masses at deviations $-1,0,1$ are $1/4,1,1/4$. Summing first over its deviation gives
\[
      Z=\sum_{k\in\Z} F_h(k)^2+
                 \tfrac12\sum_{k\in\Z}F_h(k)F_h(k+1).
\]
The two side sums agree by the symmetry $F_h(-k)=F_h(k)$. Applying $2ab\le a^2+b^2$ shows
\[
             \sum_k F_h(k)^2\le Z\le
                         \tfrac32\sum_k F_h(k)^2 .
\]
For $1\le k\le h$, use $-\log(1-x)\ge x$ on each ratio to obtain
\[
      -\log F_h(k)\ge
            2\sum_{\ell=1}^k\frac{2\ell-1}{h+\ell}
                  \ge k^2/h.
\]
For $1\le k\le h/2$, writing the reciprocal ratio as $1+(2\ell-1)/(h-\ell+1)$ gives instead
\[
                       -\log F_h(k)\le4k^2/h.
\]
Thus summing at least through $\floor{\sqrt h/2}$ gives a constant times $\sqrt h$ as a lower bound, while comparison with the integral of $\exp(-2x^2/h)$ gives the matching upper bound. The factor $1/2$ in the lower range keeps it within $h/2$ even for small $h$.

We conclude that $Z$ is comparable to $\sqrt h$ in a strip with only three possible transverse values. The two kinds of cone volumes have orders $\sqrt h$ and one respectively. This confirms directly why a single direction can carry the entire growing part of the entropy scale. Neither of these finite sums is needed for generating the label.

\ch{Exact rejection}{Exact rejection with overlapping cones}{reject}
We now pass from the deterministic bounds to a probability experiment. For this chapter suppose that an endpoint routine can enclose $2^KR_j(k)$ to any specified positive dyadic width within its block. The next chapter constructs that routine. We first analyze an ideal experiment in which entire random addresses exist. We then show how the actual experiment makes identical decisions by looking at only a few of their bits.

\topic{The labeled experiment}
Normalize the envelope on pairs $(j,k)$, keeping separate all copies of a point on a common face. Draw a label with probability $2^dV_j/W$, then independent geometric variables with
\[
                     \Pr(t_i=t)=2^{-t-1}
                   \qquad (t=0,1,\ldots).
\]
Independently draw $a_i'$ uniformly from $\{0,\ldots,n_{ji}-1\}$ and form $k_i=n_{ji}t_i+a_i'$. For a specified tuple, Euclidean division uniquely determines the block indices and residues. The probability of this pair is exactly
\[
          \frac{2^dV_j}{W}
          \frac{2^{-K-d}}{V_j}
                =\frac{2^{-K}}{W}.
\]
There is no conditioning on feasibility. A tuple outside the target support still has its indicated proposal probability.

The acceptance threshold is
\begin{equation}\label{threshold}
         f_j(k)=\frac{h_j(k)}{m(U_jk)},
                 \qquad h_j(k)=2^K R_j(k).
\end{equation}
By \eqref{product} it lies in $[0,1]$. Accept when the independent continuous uniform $U$ satisfies $U<f_j(k)$.

\begin{prop}\label{trial}
The probability in a single trial of accepting and returning $y+Bz$ equals $R(z)/W$. The acceptance probability is $\alpha=Z/W\ge1/C$.
\end{prop}
\begin{proof}
For a fixed $z$, the possible labels are exactly those with $z\in C_j$. Within each one $k=U_j^{-1}z$ is unique. The corresponding contribution is
\[
             \frac{2^{-K}}W\,\frac{2^K R(z)}{m(z)}
                       =\frac{R(z)}{Wm(z)}.
\]
The factor $2^K$ cancels separately in each term, so this calculation requires no agreement of block indices across labels. There are $m(z)$ such terms. Sum first over those labels and then over $z$ and use the mass bound from \see{scales}.
\end{proof}

\topic{Three kinds of points}
In the six sectors of the running example the origin has threshold $1/6$ in each label. Each contribution is $1/(6W)$, so the mass returned at the mode in a single trial is $1/W$.

Take next the nonzero displacement $(b,0)$ with $b>0$. Its two representations have one zero coordinate each. Each of the two labels contributes
\[
             \frac{R((b,0))}{2W}.
\]
A displacement $(b+c,-b)$ with $b,c>0$ lies inside just the sector spanned by $(1,-1)$ and $(1,0)$. It has tuple $(b,c)$ and contributes the whole $R((b+c,-b))/W$ from that label.

The factor $m$ is needed even in the first block, where $K=0$. The law of the address within each label is uniform there, but the number of representations of different points is unequal.

\lead{An alternative identity}
Given the unlabeled proposal one could divide $R(z)$ by the sum of all envelopes covering $z$. In our fan, the minimal face containing $z$ is common to all these labels. Its primitive rays are the same, and linear independence fixes their coefficients. All other coefficients vanish. Since each oriented ray has a single width, $K$ agrees across labels. The sum of the covering envelopes is therefore $m(z)2^{-K}$, giving precisely \eqref{threshold}. Within a block the only possible change in this denominator comes from $m(z)$.

\topic{Monotonicity inside a block}
The inequality $R_j(k)\le\prod_i r_{g_i}(k_i)$ alone does not imply monotonicity of $R_j$. A function below a decreasing function could still oscillate. We need a separate comparison.

\begin{lemma}\label{monotone}
For every $k\in\N^d$ and every generator index $i$,
\[
                         R_j(k+e_i)\le R_j(k).
\]
Consequently $h_j$ is coordinatewise nonincreasing on a fixed block.
\end{lemma}
\begin{proof}
If $k+e_i$ is infeasible its relative mass is zero. Otherwise downward closure gives feasibility of both $k$ and $e_i$. In a cell which $g_i$ increases, the starting count at $k$ is at least the starting count at zero. Each forward difference of the negative log mass has therefore increased weakly. In a cell which $g_i$ decreases, the starting count is at most that at zero, so each downward difference also increases weakly.

Equivalently the same-sign increment inequality gives
\[
                   R_j(k+e_i)\le R_j(k)R_j(e_i).
\]
The second factor is at most one by maximality of $y$. Within a block the factor $2^K$ is constant.
\end{proof}

Across a block boundary this assertion need not hold for $h_j$. When $t_i$ increases by one the scaling factor doubles. For this reason all block indices are drawn before refining any address.

\topic{The box determined by a prefix}
Fix $j,t$ and write $b_i=\log_2 n_{ji}$. Use exactly $b_i$ binary digits for residue $i$, retaining leading zeros. At depth $p$ reveal $p_i=\min(b_i,p)$ digits. If the prefix has integer value $c_i$, the possible coordinates satisfy
\[
 \begin{aligned}
       l_i&=n_{ji}t_i+c_i2^{b_i-p_i},\\
       h_i&=l_i+2^{b_i-p_i}-1 .
 \end{aligned}
\]
The notation $h_i$ for an upper coordinate is local to the box and distinct from the function $h_j(k)$ of \eqref{threshold}. Every integer tuple of the box occurs with equal conditional probability given just the address prefixes.

For a prefix illustration only, let the diagonal width be sixteen and the horizontal width four, and take $t=(0,0)$. At depth two the prefixes $01,00$ give
\[
                         [4,7]\times\{0\}.
\]
All possible points belong to a shared ray. The multiplicity is exactly two. With prefixes $00,01$ the box is instead $[0,3]\times\{1\}$. Some completions lie on a ray and the others in the sector interior. The multiplicity is unresolved.

\topic{Bounding the threshold on the box}
Call a box exceptional if some coordinate satisfies $l_i=0<h_i$. In a nonexceptional box each coordinate is either identically zero or everywhere positive. By \see{fan} the multiplicity is then a fixed integer $m_Q$.

For a nonexceptional box obtain certified intervals $[L_l,H_l]$ and $[L_h,H_h]$ for $h_j(l)$ and $h_j(h)$, each of width at most $\delta_p=2^{-p-4}$. Use the range
\[
       I_Q=[L_h/m_Q,H_l/m_Q]\cap[0,1].
\]
Lemma~\ref{monotone} shows that this interval contains all thresholds. Its width is bounded by
\begin{equation}\label{ordinary}
           |I_Q|\le h_j(l)-h_j(h)+2\delta_p.
\end{equation}
When the far corner is infeasible its interval is exactly $[0,0]$. If the near corner is infeasible, every completion is infeasible and both intervals vanish. A feasible near corner and an infeasible far corner are also allowed.

For an exceptional box take $I_Q=[0,1]$. This discards all numerical information at this stage but prevents treating a boundary threshold as if it applied in the interior. Exceptionality disappears when the relevant coordinates have been fully read.

\topic{The uniform threshold}
After reading $p$ digits of $U$, let $J_p$ be the closed interval with these leading digits, of length $2^{-p}$. We use closed intervals at both ends so binary representation conventions cannot cause a false decision. The possible overlap of adjacent intervals has probability zero.

If $\sup J_p<\inf I_Q$ every completion accepts. If $\inf J_p>\sup I_Q$ every completion rejects. Any other outcome requests another digit. For each fixed address, eventually the box is a singleton and the enclosure width tends to zero. The intervals $J_p$ converge to $U$. Unless $U=f_j(k)$, some finite stage decides correctly. Conditional on a discrete address, equality has probability zero. This proves almost sure decision in one trial.

An almost sure decision is insufficient for the cost bound. In principle the test might wait until the entire address is known on most trials. We quantify how often intervals can still overlap at an early depth.

\topic{A one-axis variation estimate}
Consider a nonincreasing function $g$ into $[0,1]$ on an integer interval partitioned into consecutive pieces $[l_s,h_s]$, $1\le s\le M$. Then
\[
 \begin{aligned}
 \sum_s(g(l_s)-g(h_s))
 &=g(l_1)-g(h_M)\\
 &\quad-\sum_{s<M}(g(h_s)-g(l_{s+1}))\\
 &\le1.
 \end{aligned}
\]
The subtracted terms are nonnegative jumps between successive pieces. For a uniform address and pieces of equal size, the expected within-piece oscillation is therefore at most $1/M$. With singleton pieces the oscillation is identically zero.

A sharp jump near the boundary presents no special difficulty. For example if $g$ is one through a last feasible address and zero thereafter, there is at most one piece with a nonzero oscillation. The estimate requires no derivative bound.

\topic{Variation on a product grid}
\begin{lemma}\label{osc}
Under a uniform complete address conditional on $j,t$, the random box at depth $p$ satisfies
\[
              \E[h_j(l)-h_j(h)\mid j,t]\le d\,2^{-p}.
\]
\end{lemma}
\begin{proof}
For $i=0,\ldots,d$ let $v^{(i)}$ use upper endpoints on the first $i$ axes and lower endpoints on all remaining axes. Then
\[
 h_j(l)-h_j(h)=\sum_{i=1}^d
       \bigl(h_j(v^{(i-1)})-h_j(v^{(i)})\bigr).
\]
For term $i$ fix all prefixes except the one on axis $i$. The other coordinates of the two arguments agree and are now fixed. On axis $i$ the term is a within-piece decrease of a single monotone function. When $p<b_i$ there are exactly $2^p$ equiprobable pieces, giving conditional mean at most $2^{-p}$. When $p\ge b_i$ the term vanishes. Remove the conditioning and sum over axes.
\end{proof}

\topic{Exceptional boxes}
For $l_i=0<h_i$ we must have $t_i=0$, $p<b_i$ and the first $p$ digits all zero. Given $j,t$ the probability is at most $2^{-p}$ for each $i$, so
\[
            \Pr(Q\text{ exceptional}\mid j,t)\le d2^{-p}.
\]
An atom at coordinate zero can be quite probable. In particular a width-one address in block zero is always zero. It is never exceptional because $l_i=h_i=0$. The estimate concerns uncertainty about membership, not probability mass on the face itself.

Combining this estimate with Lemma~\ref{osc} and \eqref{ordinary} proves
\[
                 \E[|I_Q|\mid j,t]\le2d\,2^{-p}+2\delta_p .
\]

\topic{A uniform decision tail}
Let $D$ be the number of rounds required. Imagine all addresses and the threshold drawn in advance. Define the prefix box even on paths where the algorithm would have stopped earlier. If $D>p$, the interval for $U$ at stage $p$ meets $I_Q$. In particular the full $U$ must lie in the enlargement of $I_Q$ by $2^{-p}$ on each side. It is independent of the full address, so
\[
 \begin{aligned}
  \Pr(D>p\mid j,t)
    &\le\E[|I_Q|\mid j,t]+2^{1-p}\\
    &\le(2d+3)2^{-p}.
 \end{aligned}
\]
We denote $2d+3$ by $C_D$. The argument also covers a box whose enclosing intervals at successive stages are not nested. Survival implies ambiguity at the particular stage used in the estimate.

The averaging here precedes any conditioning on survival. Given survival, the boxes with a large drop in mass could be disproportionately likely. Replacing their conditional distribution by the uniform grid would invalidate the proof. In \see{cost} we use the bound for the probability of reaching each round, which avoids that conditioning altogether.

\topic{An entire comparison by hand}\label{sec:transcript}
Choose the sector with directions $(1,-1),(1,0)$ for the numerical table. Its widths are $1024$ and $64$. Suppose the two geometric variables are zero. We will follow a possible transcript whose second residue equals one and whose first residue starts with the nine bits
\[
                         000000001 .
\]
The first residue has ten digits and the second has six. For the threshold take the first nine digits $001000000$, giving the closed interval $[64/512,65/512]$ at the ninth stage.

The second residue starts with five zeros and ends in one. For each of the first five rounds its possible values include zero and a positive value. The first residue also includes zero. At round six the second residue has been fixed to one. The unresolved first coordinate still straddles the boundary. At rounds seven and eight the first coordinate remains in an interval beginning at zero. With the rule of \see{algorithm}, every one of these eight rounds returns the safe range $[0,1]$.

\tab{\begin{tabular}{@{}rrrl@{}}
\toprule Depth & Diagonal & Horizontal & Pattern\\\midrule
1 &$[0,511]$&$[0,31]$&uncertain\\
5 &$[0,31]$&$[0,1]$&uncertain\\
6 &$[0,15]$&$\{1\}$&uncertain\\
7 &$[0,7]$&$\{1\}$&uncertain\\
8 &$[0,3]$&$\{1\}$&uncertain\\
9 &$[2,3]$&$\{1\}$&interior\\\bottomrule
\end{tabular}}{Selected stages of the same trial. The last diagonal bit is still free when the membership becomes certain.}

At depth nine both coordinates are positive. The two corners have layer displacements
\[
                 (3,-2,-1),\qquad(4,-3,-1).
\]
Use the relative layer mass $F_h$ from \see{scales}. The smaller possible acceptance threshold, at the far corner, is
\[
                       \tfrac14 F_{255}(4) F_{255}(3).
\]
Here $m=1$ and $2^K=1$. Each individual ratio in the product before squaring is at least $252/259=36/37$. The product has fourteen factors when expanded. Bernoulli's inequality gives
\[
  \tfrac14(36/37)^{14}\ge
             \tfrac14(1-14/37)=23/148 .
\]
The certified lower endpoint can fall below the true far value by at most $2^{-13}$. Since
\[
                  23/148-2^{-13}>65/512,
\]
the entire box accepts. The remaining diagonal digit decides between the two points with equal conditional probabilities.

\topic{What a rejection can save}
Keep the same label and block but suppose the first two horizontal bits are $01$ and the first two diagonal bits are $01$. The box is now
\[
                  [256,511]\times[16,31].
\]
Its zero pattern is fixed. Even its near corner would remove sixteen units from the upper left cell of layer three, whose starting count is one. Both corner enclosures are exactly zero. If the threshold bits are $10$, the threshold lies in $[1/2,3/4]$ and rejection is certain.

Only four address digits were read. Eight further diagonal digits and four horizontal digits can be discarded. With larger balanced layers the number of unused diagonal digits can grow without limit on precisely this kind of event. The number of comparison rounds in this example remains two.

A far corner outside the support alone would not suffice for this rejection. In the first example the far endpoint of an early box could have been infeasible even though the eventual proposal was accepted. The algorithm protects that possibility by requiring a bound on the largest acceptance value in the box.

\ch{Certified arithmetic}{Certified arithmetic in several directions}{arith}
The preceding argument asked for an interval of width $2^{-p-4}$ at a corner. A literal evaluation of the weight ratio is exact, yet even a single displacement of order $\sqrt N$ can involve exponentially many factors in the binary input length. We give an evaluation method with polynomial dependence on the precision and on the block index sum and only quasi-linear dependence on the input length.

Two features simplify the calculation. First, a direction that touches a small cell has a short address range in the current block. We can execute all such moves exactly. Second, the large linear terms of the remaining log factorials can be grouped by direction before any rounding. Mode inequalities make these grouped terms small.

\topic{The precise interface}
Let $g_i=BU_je_i$, let $k$ be any integer tuple in block $t$, so $n_{ji}t_i\le k_i<n_{ji}(t_i+1)$ for each $i$. This includes every corner of every prefix box. Choose the precision $p$ independently of the prefix depth and put
\[
 K=\sum_i t_i,\qquad v=p+K+2,\qquad p\ge1 .
\]
The constants throughout this chapter may depend on the fixed fan, matrix and weights. They are independent of $j,t,p,b$. Write $M_i=\min_{h:g_{hi}\ne0}(y_h+1)$ with $g_{hi}$ the entry in cell $h$ of direction $i$.

\begin{prop}\label{cert}
For any such tuple one can return dyadic endpoints enclosing
\[
                     2^K R_j(k)
\]
in $[0,1]$ with width at most $2^{-p-4}$, using at most
\[
                 \operatorname{poly}(v)\,\soft(L+v)
\]
bit operations. An infeasible corner returns $[0,0]$.
\end{prop}

The exponent of the polynomial is fixed. Its value has no bearing on the convergence of the expected cost sum. We will nevertheless distinguish polynomially many operations from operations on polynomially many bits, since only the former combined with a suitable length bound gives the claimed dependence on $L$.

\topic{Why absolute precision is delicate}
For a feasible point put $\Delta_h=\sum_i k_i g_{hi}$. One expression for its log ratio is
\[
        \sum_h\left(\Delta_h\log w_h
               -\log\frac{(y_h+\Delta_h)!}{y_h!}\right).
\]
The sum may be near zero while the individual terms are enormous. For a transfer between equal large cells, two terms of order $|\Delta_h|\log y_h$ almost cancel. A relative approximation to either term can be useless in the result.

There is another issue in the exponential. A bound on the absolute error of $R_j(k)$ before multiplication by $2^K$ would lose $K$ bits. We can afford these extra bits because $K$ has a geometric tail. What we cannot afford is to compute order $L$ terms of a series each requiring arithmetic on $L$ bits whenever $p$ is small.

Our construction uses exact rational finite sums. The only errors in the main version will be explicit series tails and a final dyadic rounding. In particular, no assumption about the behavior of a hardware logarithm near one is necessary.

\topic{The size of each step}
By Proposition~\ref{widths}, throughout the block
\begin{equation}\label{kbound}
     0\le k_i<(t_i+1)n_{ji}
                       \le D_0(K+1)\sqrt{M_i}.
\end{equation}
The same bound holds for a corner even if its far end leaves the support. Compute $y+\sum_i k_i g_i$ as signed integers first. Their lengths are $O(L+\log(v+1))$ since $M_i\le N+1$ and there are fixedly many directions. Any negative entry certifies a zero target. The equalities are automatic by the definition of the generators.

Suppose henceforth that the corner is feasible. Every partial sum obtained by applying any subset of its directions is feasible. This follows cell by cell since the displacements in one cell never cancel. A decreasing cell cannot have lost more at an intermediate step than it has at the end.

\topic{Short directions}
Fix a large integer $B_*$ depending only on the model. A direction is short for this evaluation if
\[
                         M_i\le B_*v^2.
\]
Let $S$ be the set of short directions and $T_*$ its complement. The partition may change when a higher precision is requested. It is only a way to evaluate a given number. The random experiment and its widths are unchanged.

Apply the short directions first and denote the result by
\[
        y'=y+\sum_{i\in S}k_i g_i,\qquad
        P_s=q(y')/q(y).
\]
From \eqref{kbound} each short multiplier is at most $D_0\sqrt{B_*}v^2$. In particular if $C_0=dGD_0$ then
\begin{equation}\label{short}
                |y'_h-y_h|\le C_0\sqrt{B_*}v^2 .
\end{equation}
The point $y'$ is feasible and $0<P_s\le1$ by maximality of $y$.

Compute $P_s$ exactly. At a cell with change $a>0$ its factor is $w_h^a/\prod_{\ell=1}^a(y_h+\ell)$. With change $-a$ it is $\prod_{\ell=0}^{a-1}(y_h-\ell)/w_h^a$. Each factor has $O(L+1)$ bits before multiplication of the individual linear terms, since the intermediate counts are feasible. Weight numerators and denominators have fixed size. The entire numerator and denominator therefore have lengths
\[
                       O_{B_*}(v^2(L+1)).
\]
This estimate even allows unreduced fractions. It bounds the lengths by the sum of lengths of multiplied factors.

\topic{A cell touched by both groups}
The short classification does not mean that every cell it affects is small. In the running strip the horizontal direction changes a small third layer and also the large first layer. The diagonal direction changes the first two large layers. When horizontal motion is treated first, the factorials in the first layer must start their remaining motion at the shifted counts.

For example write $a_1=a_2=h$, $a_3=1$, take $h>B_*v^2$ and suppose the two multipliers in the sector $(1,-1),(1,0)$ are $k$ and $b$. Feasibility gives $0\le b\le1$. In the upper left cell of the first layer the factorial ratio splits as
\[
        \frac{h!}{(h+b+k)!}
       =\frac{h!}{(h+b)!}\,
                \frac{(h+b)!}{(h+b+k)!}.
\]
Using $h$ again in the second factor would give a spurious ratio. At $b=1$ the quotient of the correct second factor by the one based at $h$ is
\[
                         \frac{h+1}{h+k+1}.
\]
It tends to one on the square-root scale but can still change a comparison at high precision. We therefore keep the shift in both the linear and nonlinear terms.

\topic{Uniform bounds after the shift}
For a cell touched by at least one direction of $T_*$, write
\[
         Y_h=y'_h,\qquad
         H_h=\sum_{i\in T_*}k_i g_{hi}.
\]
Then $y_h+1>B_*v^2$. By \eqref{short},
\[
       \frac{|y'_h-y_h|}{y_h+1}
                    \le C_0/\sqrt{B_*}.
\]
Choose $B_*$ sufficiently large that the right side is at most $1/8$, and also $B_*\ge8$. Since $1/(y_h+1)\le1/8$, we obtain
\[
            \tfrac34(y_h+1)\le Y_h\le\tfrac98(y_h+1).
\]
In particular all denominators used below are positive.

For each direction touching the cell, $M_i\le y_h+1$. Thus \eqref{kbound} implies
\[
                  |H_h|\le C_0(K+1)\sqrt{y_h+1}.
\]
Taking $B_*$ larger if necessary yields both
\begin{equation}\label{cellbounds}
 \frac{|H_h|}{Y_h}\le\frac14,\qquad
 \frac{H_h^2}{Y_h}\le2C_0^2(K+1)^2 .
\end{equation}
For the first inequality use $(K+1)/\sqrt{y_h+1}\le1/\sqrt{B_*}$. The second requires no further enlargement. The square in its numerator is essential for summing a Taylor error over all factors of the cell.

\topic{Separating the linear part}
Let $L_*$ denote the log of the ratio from $y'$ to the final point. A cell with integer increment $H>0$, starting at $Y$, contributes
\[
            H\log(w/Y)
               -\sum_{s=1}^H\log(1+s/Y).
\]
For a decrement of size $a=-H>0$ the contribution is
\[
            H\log(w/Y)
               +\sum_{s=0}^{a-1}\log(1-s/Y).
\]
The distinct starting indices matter. Removing one unit uses $Y$ as its factorial factor and has zero nonlinear correction. Adding one uses $Y+1$ and has correction $-\log(1+1/Y)$.

Write $B_h$ for the indicated nonlinear correction, zero for no change. All corrections are nonpositive. Regrouping the remaining terms by direction gives
\begin{equation}\label{split}
 L_*=\sum_{i\in T_*} k_i\log Q_i'
                         +\sum_h B_h,
\end{equation}
where
\[
            Q_i'=\prod_{h:g_{hi}\ne0}
                           (w_h/Y_h)^{g_{hi}} .
\]
These are positive rationals obtained by a fixed number of multiplications and divisions. The rational product is formed before evaluating any logarithm.

\topic{Controlling an unshifted linear term}
We first prove a bound with $Y_h$ replaced by the original $y_h$. Write $Q_i$ for that product. Since $M_i>B_*v^2$ on a long direction and $|g_{hi}|\le G$, we can and do take $B_*\ge4(G+1)$. Both $y+g_i$ and $y-g_i$ are feasible. In particular the mode gives two independent inequalities
\[
          \log\frac{q(y\pm g_i)}{q(y)}\le0 .
\]
Apply the preceding factorial decomposition with a single step of either sign. This yields
\[
       0\ge\log Q_i+B^+,\qquad
       0\ge-\log Q_i+B^-.
\]
Each correction is a sum of at most $mG$ logarithms with arguments $1+x$ and $|x|\le G/(M_i-1)\le1/2$. From $|\log(1+x)|\le2|x|$,
\[
            |B^\pm|\le 4mG^2/M_i .
\]
The first mode inequality bounds $\log Q_i$ above and the second bounds it below. Therefore
\begin{equation}\label{unshifted}
                    |\log Q_i|\le4mG^2/M_i .
\end{equation}
Using only the forward ratio would leave open a large negative linear term. The availability of the reverse step follows from the classification of long directions, even if the reverse ray is listed under another label.

\topic{Effect of the short moves}
Although $y'$ is feasible, it need not be a mode. The two-sided argument cannot be repeated there. Instead subtract the unshifted logarithm to obtain
\[
         \log Q_i'-\log Q_i=
             -\sum_h g_{hi}\log(Y_h/y_h),
\]
with summation over the support of $g_i$. For each such cell $y_h\ge M_i-1\ge M_i/2$. The relative shift from $y_h$ has magnitude at most $2C_0/\sqrt{B_*}\le1/2$ for sufficiently large $B_*$. Hence
\[
          |\log(Y_h/y_h)|
             \le 4C_0\sqrt{B_*}v^2/M_i .
\]
Combining with \eqref{unshifted} gives
\begin{equation}\label{shifted}
   |\log Q_i'|\le C_2\sqrt{B_*}v^2/M_i,
   \qquad C_2=4mG^2+4mGC_0 .
\end{equation}
The constant $C_2$ is independent of $B_*$. This separation avoids a circular choice of cutoff.

Since $M_i>B_*v^2$, the last bound is at most $C_2/\sqrt{B_*}$. We take $\sqrt{B_*}\ge 2C_2$ so $|\log Q_i'|\le1/2$. Combining instead with \eqref{kbound} proves
\begin{equation}\label{weighted}
       k_i|\log Q_i'|
           \le D_0 C_2(K+1)v\le D_0 C_2v^2 .
\end{equation}
For example all earlier choices are satisfied by taking $B_*$ to be the square of an integer at least
\[
           16(1+C_0+C_2+G).
\]
No test involving an unknown numerical error determines which directions to treat as short.

\topic{An absolute bound for the remaining log}
The bound \eqref{weighted} controls the entire linear part. For the nonlinear terms use \eqref{cellbounds} and $|\log(1+x)|\le2|x|$ again. Each changing cell contributes at most
\[
              2|H_h|^2/Y_h\le4C_0^2(K+1)^2
\]
in absolute value. Therefore, putting $C_3=dD_0C_2+4mC_0^2$, we have
\begin{equation}\label{sizeL}
                          |L_*|\le C_3v^2.
\end{equation}
The bound matters even though the final scaled ratio is at most one. We are about to approximate $L_*$ before it is recombined with $P_s$. The intermediate exponential can be controlled by a function of $v$ alone.

There is also a useful sign observation. All the steps after the short moves increase cone coordinates from a feasible tuple. By Lemma~\ref{monotone}, $q$ cannot increase. Consequently $L_*\le0$. We will exploit this stronger statement in the error budget. It holds even though the individual linear terms in \eqref{split} can be positive.

\topic{Allocating the error backwards}
For a feasible corner the desired number is
\[
                    A_*=2^K P_s \exp(L_*).
\]
Both $P_s$ and $2^K$ are exact. Since $P_s\le1$, an interval for $\exp(L_*)$ of width $2^{-p-K-6}$ suffices before final rounding. Set
\[
                  b_*=p+K+10,\qquad \delta=2^{-b_*}.
\]
We will compute a rational $S_*$ with $|S_*-L_*|\le\delta$. Replace it by $S=\min(S_*,0)$. Projection onto the negative half-line cannot increase its distance from $L_*$. On that half-line the derivative of $\exp$ is at most one, so
\[
                   |\exp(S)-\exp(L_*)|\le\delta.
\]
A rational approximation to $\exp(S)$ of absolute error at most $\delta$ will then have total error at most $2\delta$. After multiplication the interval radius is at most $2^{K+1}\delta$. This leaves room for rounding both endpoints outwards.

The extra $K$ bits in this schedule enable us to retain the short product directly. No arbitrary-precision logarithm of that possibly tiny rational is needed. In particular we avoid an external accuracy assumption on a log routine for general binary inputs.

\topic{A rational series for the directional log}
For a positive $Q=Q_i'$ put
\[
              z=\frac{Q-1}{Q+1}.
\]
Since $|\log Q|\le1/2$ and $z=\tanh((\log Q)/2)$, we have $|z|\le|\log Q|/2\le1/4$. The inequality follows by integrating the derivative of $\tanh$, bounded by one. It can also be seen by differentiating the inverse series.

The identity
\[
 \log Q=2\int_0^z\frac{du}{1-u^2}
       =2\sum_{\ell=0}^{T-1}
                 \frac{z^{2\ell+1}}{2\ell+1}+\epsilon_T
\]
has remainder bounded by
\[
                |\epsilon_T|
            \le\frac{2|z|^{2T+1}}{1-|z|^2}.
\]
This follows by integrating the geometric-series remainder along the real segment from zero to $z$. The same absolute bound works for either sign. When $Q=1$, $z=0$ and the log is exactly zero.

For the weighted error keep one power of $z$ separate. Equation~\eqref{weighted} gives
\[
          k_i|\epsilon_T|
                \le 2D_0C_2v^2\,16^{-T}.
\]
Bounding $|z|$ by $1/4$ in every factor before multiplying by $k_i$ would introduce an unnecessary large count into the error bound. The retained factor uses the cancellation already supplied by the two mode inequalities.

\topic{Guard digits and exact denominators}
Suppose $z=A/B$ with $B>0$. An explicit common denominator for the preceding series is
\[
                  B^{2T-1}\prod_{\ell=0}^{T-1}(2\ell+1).
\]
Every term divides this denominator after including its numerical factor. Form the integer numerator of the entire partial sum and multiply that numerator by $k_i$ exactly. The denominator has
\[
                O(T(\bits(B)+\log(T+1)))
\]
bits. Since $Q_i'$ involved a fixed number of original counts, $\bits(B)=O(L+\log(v+1))$. The numerator gains at most the lengths of the powers of $A$, the multiplier and the addition of $T$ terms, still within a polynomial in $v$ times $L+v$ when $T$ is polynomial in $v$.

This calculation also identifies the extra precision that a rounded implementation would need. If the computed log has error at most $2^{-b}$ then its contribution after multiplication can be in error by $k_i2^{-b}$. For a budget $\delta/(2d)$ it suffices to use
\[
 b\ge b_*+\ceil{\log_2(2d)}
                    +\ceil{\log_2(k_i+1)} .
\]
The last term can be of order $L$. In the rational implementation it is paid as integer length, with no increase in the number of terms.

\topic{The nonlinear expansion}
For $|x|\le1/4$ write
\[
          \log(1+x)=
             \sum_{\ell=1}^T\frac{(-1)^{\ell+1}x^\ell}{\ell}
                        +e_T(x).
\]
Absolute convergence gives
\[
                    |e_T(x)|\le 2|x|^{T+1}.
\]
On a cell with $a=|H_h|>0$ there are $a$ arguments of magnitude at most $a/Y_h$. Summing the errors before using the bound by $1/4$ gives
\[
 \begin{aligned}
       \sum_s|e_T(\pm s/Y_h)|
          &\le 2a(a/Y_h)^{T+1}\\
          &=2(a^2/Y_h)(a/Y_h)^T\\
          &\le4 C_0^2(K+1)^2\,4^{-T}.
 \end{aligned}
\]
The two powers of $a$ in the numerator are exactly the combination controlled by the directional width bound. A termwise precision fixed independently of the number of factors would not justify the same conclusion.

Let $S_\ell(n)=\sum_{s=1}^n s^\ell$ for $n\ge0$ and $\ell\ge1$. The truncated correction is
\[
  \begin{cases}
   \displaystyle\sum_{\ell=1}^T
       \frac{(-1)^\ell S_\ell(a)}{\ell Y_h^\ell},
       &H_h=a>0,\\[6pt]
   \displaystyle-\sum_{\ell=1}^T
       \frac{S_\ell(a-1)}{\ell Y_h^\ell},
       &H_h=-a<0 .
  \end{cases}
\]
For the second expression the zero index contributes nothing for positive powers. The all-negative signs follow from $\log(1-x)=-\sum_{\ell\ge1}x^\ell/\ell$.

\topic{Power sums at binary arguments}
A direct loop to $a$ would defeat the series method. To evaluate all the needed sums, define $S_0(n)=n$. Telescope the binomial expansion of $(s+1)^{\ell+1}-s^{\ell+1}$ from $s=1$ through $n$. This gives
\[
       (n+1)^{\ell+1}-1
           =\sum_{j=0}^\ell\binom{\ell+1}{j}S_j(n).
\]
The coefficient of $S_\ell$ is $\ell+1$. Thus in increasing order of $\ell$ we compute
\[
 S_\ell(n)=\frac{(n+1)^{\ell+1}-1
         -\sum_{j<\ell}\binom{\ell+1}{j}S_j(n)}{\ell+1}.
\]
The division is exact because the identity holds for the integer sums. At $n=0$ all results are zero, including the base $S_0$.

For $\ell=1$ the formula gives $n(n+1)/2$. For $\ell=2$ it gives
\[
           3S_2(n)=(n+1)^3-1-n-3S_1(n).
\]
For a decrement of size two, $n=1$, the first two corrections are therefore $-1/Y_h-1/(2Y_h^2)$. These are the first two terms of $\log(1-1/Y_h)$ as required by direct removal of two units.

\topic{Lengths in the power-sum recurrence}
For $n\ge1$ and $0\le\ell\le T$,
\[
              0\le S_\ell(n)\le n^{\ell+1}.
\]
All binomial coefficients on row $\ell+1$ are bounded by $2^{\ell+1}$. Powers of $n+1$, intermediate products and their partial sums therefore have
\[
               O((T+1)(1+\bits(n))+\log(T+1))
\]
bits. These direct bounds are stronger than repeatedly applying a generic length-doubling rule through the recurrence.

Pascal addition forms all coefficients in $O(T^2)$ integer operations. Successive multiplication forms the powers of $n+1$ in $O(T)$ more. Computing the triangular sums then takes $O(T^2)$ operations. The counts depend on the expansion order, even if $n$ is much larger than the number of operations.

For the cell correction use the denominator $T!\,Y_h^T$. Each $\ell Y_h^\ell$ divides it. The factorial here has argument $T$, unrelated to a count factorial. Its length is at most $O(T\log(T+1))$. Multiplying each power sum by the appropriate integer cofactor and adding the numerators costs polynomially many operations on numbers of length
\[
                    O(T(L+v+\log(T+1))).
\]
These bounds apply also to a signed numerator obtained by alternating addition.

\topic{Choosing the truncation order}
Let $C_4=2dD_0C_2+4mC_0^2$. The directional and cell remainder bounds together give total error at most
\[
                        C_4 v^2 4^{-T}.
\]
Choose the least positive integer $T$ with
\[
                      4^T\ge 2^{b_*}C_4v^2.
\]
All constants can be rounded up to integers. Bit lengths and an integer comparison suffice for the choice. In particular
\[
               T=O(p+K+\log(v+1)+1)=O(v).
\]
Sum the truncated directional terms and the cell corrections as exact rationals. There are only $d+m$ groups. The product of their denominators has length at most the sum of their lengths. This proves the claimed bound on $S_*$ and the error $|S_*-L_*|\le\delta$.

\lead{Dependence on the center}
No fitted coordinate entered this calculation. In particular it makes no difference if some algebraic coordinate of the real center was separated from zero only at very high precision during mode preparation. Every starting value used here is a count in an integer table.

\topic{A certified exponential}
For completeness we give a finite rational algorithm even for the last exponential. Let $S\le0$ be the projected rational approximation. If $S\le-b_*$, then $\exp(S)\le2^{-b_*}=\delta$. Set $E=0$ in this case and proceed directly to the rounding step. The Taylor order below relies on this cutoff.

In the remaining case $|S|\le b_*$. Use the Taylor polynomial
\[
                    E=\sum_{j=0}^{n-1}S^j/j!,
           \qquad n=8(b_*+1).
\]
On the segment from $S$ to zero all derivatives of $\exp$ are at most one. Taylor's theorem therefore gives
\[
              |\exp(S)-E|\le |S|^n/n!.
\]
Integrating $\log x$ from one to $n$ gives $\log(n!)\ge n\log n-n+1$. Hence
\[
               |S|^n/n!\le(e b_*/n)^n\le2^{-n}<\delta .
\]
This is an absolute error guarantee. The intermediate terms may be much larger than the final value but are kept as exact rationals.

If $S=A/B$ with $B>0$, use $(n-1)!B^{n-1}$ as a common denominator. The numerator is a sum of the integers
\[
               A^jB^{n-1-j}\frac{(n-1)!}{j!}.
\]
Their lengths are bounded by
\[
      O(n(\bits(|A|+1)+\bits(B)+\log(n+1))).
\]
Since $n=O(v)$ the previous polynomial length bound is maintained. There is no loop of length proportional to the original counts.

\topic{Rounding the answer}
Compute $P=2^K P_s E$ as a rational. With the stated error budget,
\[
                |P-A_*|\le2^{K+1}\delta=2^{-p-9}.
\]
Form $P\pm2^{-p-9}$. Round the lower endpoint down and the upper endpoint up to the grid of spacing $2^{-p-7}$. Each rounding can be done by signed integer division after a binary shift. Intersect the result with $[0,1]$. The width before intersection is at most
\[
                  2^{-p-8}+2^{-p-6}<2^{-p-4}.
\]
The intersection retains the true value by \eqref{product}. If the approximation happens to be slightly negative, projecting both endpoints before accounting for the error could lose information. Here projection is done only on the certified enclosure.

The endpoint routine can be called with a larger integer precision if a particular grid is desired. Since the grid denominator has only $O(p)$ bits, later comparisons with a dyadic uniform interval are inexpensive. Division by $m(z)$ can be done by cross multiplication when comparing endpoints.

\topic{Accounting for every operation}
Write $B_0=L+v$ and recall that $m,d,G$ and the constants chosen above are fixed. The following table gives conservative bounds. The last column counts bits per intermediate integer, including denominators.

\tab{\begin{tabular}{@{}p{.40\linewidth}ll@{}}
\toprule Stage & Operations & Length\\\midrule
Support test & $O(1)$ & $O(B_0)$\\
Short product & $O(v^2)$ & $O(v^2B_0)$\\
Rational $Q_i'$ & $O(1)$ & $O(B_0)$\\
Directional sum & $O(v^2)$ & $O(v B_0)$\\
Power sums & $O(v^2)$ & $O(v B_0)$\\
Cell sum & $O(v^2)$ & $O(v B_0)$\\
Log combination & $O(1)$ & $O(v B_0)$\\
Exponential & $O(v^2)$ & $O(v^2 B_0)$\\
Final scaling & $O(1)$ & $O(v^2 B_0)$\\\bottomrule
\end{tabular}}{An exact rational implementation. A count of operations includes integer products and divisions. Powers may be formed by successive multiplication.}

Fast integer multiplication and division on $b$ bits cost $\soft(b)$ \cite{HV,BZ}. All operations in the table can be organized as integer additions, comparisons, shifts, multiplications and divisions. In particular fractions need not be reduced by a gcd after every sum because explicit common denominators have been supplied. The product of the operation bound and the largest soft length cost is at most
\[
                     \soft(v^4(L+v)).
\]
The notation allows the logarithmic factors from the lengths of the integer operands. Increasing a fixed polynomial in $v$ absorbs their $v$-dependence. This proves Proposition~\ref{cert}.

\topic{Checks on limiting cases}
If all directions are short, the remaining log is zero. The algorithm may return the scaled exact rational rounded directly. If all directions are long, $P_s=1$ and the shift estimates hold with zero change. When a long direction has multiplier zero its contribution can be omitted. A cell untouched by all remaining moves contributes no log and requires no division by its count, which might be zero.

At a tied mode the inequalities \eqref{unshifted} use weak signs. A log equal to zero creates no exceptional equality test. At the other extreme the shortcut for very negative $S$ can give a lower endpoint zero. The threshold procedure still terminates almost surely because future requests reduce the allowed width.

Finally, a method based on fast elementary functions \cite{Brent} could replace some rational sums if it provided the same directed errors and cost. The proof above needs only the finite sums and fast integer arithmetic. The distinction is useful for interpreting the programs in \see{checks}, whose direct products are suitable for small checks but do not implement the general bound.

\topic{Checking the two accepted corners}
In the transcript of \see{reject} the two directions have $M_i=256$ and $M_i=2$. For the explicit conservative $B_*$ both count as short. The routine at the far corner therefore forms exactly
\[
       P_s=\frac14
       \left(\prod_{\ell=1}^4
                    \frac{256-\ell}{255+\ell}\right)^2
       \left(\prod_{\ell=1}^3
                    \frac{256-\ell}{255+\ell}\right)^2 .
\]
It sets the remaining log to zero. Even though this call is at depth nine, the exact product has only fourteen small ratios and the small-layer factor. This is a case where the short branch can do all the work.

For comparison let the two large parameters grow together to $h$ with $h+1>B_*v^2$, while the third stays at one. Keep the same corner $(k,1)$ in the same sector, allowing $k$ to vary up to the new diagonal width minus one. The short horizontal move alone contributes
\[
                         P_s=\tfrac14 (h/(h+1))^2 .
\]
In the first layer the two positive cells of the subsequent diagonal transfer now start at $h+1$ and the negative cells at $h-1$. In the second layer all four still start at $h$. With unit weights the directional rational becomes
\[
               Q'=\left(\frac{h-1}{h+1}\right)^2,\qquad
               z=\frac{-2h}{h^2+1}.
\]
Indeed the second layer's linear factors cancel exactly, and subtracting the two squares in the numerator of $z$ gives $-4h$. Without the shift one would have obtained $Q=1$. Even in this symmetric example the shifted linear term is nonzero.

The product $k|z|$ is bounded by $2k/h$, which is of order $h^{-1/2}$ or smaller on this block. The nonlinear corrections can remain of order one because they involve terms of order $k^2/h$. This gives a concrete instance where evaluating only the directional log would miss the principal cost of displacement.

\ch{Stopping and entropy}{Stopping, entropy and total bit cost}{cost}
We have a rejection identity, a bound on ambiguity at each depth and an algorithm for producing the required enclosures. We now assemble the proof that the execution in \see{algorithm} has the required law and both resource bounds. Costs refer throughout to one execution, beginning with the given binary right-hand side.

\topic{A source of independent bits}
For analysis, give every trial separate infinite rows of independent fair bits for the label, block indices, address coordinates and threshold. A machine with a single stream can supply the requested bits in order. The next row to be read is determined entirely by information already inspected. Whichever row is requested, its next bit is independent and fair.

Fix a finite transcript of requests and replies consistent with the procedure. The event of seeing this transcript is exactly the cylinder fixing the requested bits. To prove this by induction, observe that the first request is predetermined. Once the first $r$ replies have been fixed, the next request, or the decision to stop, is determined. No unrequested bit is constrained by the induction.

Consequently the unused suffixes are independent fair strings conditional on each finite stopping transcript of positive probability. This property will justify both the completion of a successful proposal and the discard of a failed address.

\topic{Choosing a label}
Make cumulative sums $s_j=\sum_{h\le j} W_h$ with $s_0=0$. The intervals for label selection are
\[
                    [s_{j-1}/W,s_j/W).
\]
Reveal the digits of a binary uniform variable. At depth $p$ its interval is $[a/2^p,(a+1)/2^p)$ for a uniform integer $0\le a<2^p$. Decide whenever this interval lies in one label interval. The two containment tests are
\[
            2^ps_{j-1}\le aW,\qquad
                    (a+1)W\le2^ps_j.
\]
The exceptional binary representations at endpoints are immaterial. The probability of label $j$ is its interval length $W_j/W$.

At most two grid intervals can touch any one boundary. If $D_J$ denotes the number of bits requested, then
\[
                \Pr(D_J>p)\le\min(1,2J2^{-p}).
\]
The expected number of bits is bounded by a model constant. The comparisons at depth $p$ use $O(L+p)$-bit integers since the widths have products of $O(L)$ bits and there are fixedly many labels.

One could draw a uniform integer from zero to $W-1$ and compare it to the same cumulative sums. The resulting choice would have the right probabilities but might use order $\log_2 W$ bits even for two labels. Interval selection avoids reading the fine position within a large mass.

\topic{The block indices}
The probability of $t$ initial ones followed by zero is $2^{-t-1}$. Thus one geometric index costs $t+1$ bits and has mean cost two. Across all axes,
\[
              \mathcal B_{\rm block}=K+d,\qquad \E K=d.
\]
Incrementing binary counters costs at most a polynomial in $K+1$. The distribution of $K$ follows from counting weak compositions. A particular tuple with sum $k$ has probability $2^{-k-d}$. Inserting $d-1$ separators among $k$ units gives
\begin{equation}\label{Ktail}
        \Pr(K=k\mid j)=\binom{k+d-1}{d-1}2^{-k-d}.
\end{equation}
Every fixed integer moment of $K$ is therefore bounded independently of the margins. For a fixed number of axes the polynomial number of different tuples cannot overwhelm the geometric factor.

\topic{The bits read during a decision}
Each round reads one threshold bit and at most $d$ address bits. A finished coordinate reads no further bits. With $D$ as in \see{reject},
\[
 \begin{aligned}
   \E[D\mid j,t]
     &=\sum_{p\ge0}\Pr(D>p\mid j,t)\\
     &\le\sum_{p\ge0}\min(1,C_D2^{-p}).
 \end{aligned}
\]
Multiplying the final constant by $d+1$ bounds the mean decision bits. This holds uniformly for every block tuple, including those far out in the tail.

Higher moments can be bounded by the same method. For a positive integer $a$ write
\[
                 D^a=\sum_{p=0}^{D-1}((p+1)^a-p^a).
\]
The mean is a sum of polynomial increments weighted by the conditional tail probabilities. The sum converges uniformly in $j,t$. We need no independence of $K$ and $D$ to control mixed moments.

\topic{Early acceptance}
At an accepting transcript, every address consistent with the prefix would pass the comparison for every threshold consistent with its prefix. Conditional on this transcript the unused suffixes remain independent fair strings. Completing the address after the decision thus has exactly the same effect as drawing it in advance.

In the accepting transcript of Section~\ref{sec:transcript}, the box after nine rounds is $\{2,3\}\times\{1\}$. The unread diagonal bit selects $(2,1)$ or $(3,1)$ with conditional probability $1/2$ each. Their unconditional target probabilities need not be equal. Other stopping transcripts contribute different amounts to them. The full-address experiment of Proposition~\ref{trial} already adds all such contributions correctly.

At rejection we use no suffix. Taking the next available fair bit for a new trial also has the correct law by the transcript argument. The machine needs neither an infinite array nor a rule for skipping unused bits.

\topic{Law after retries}
Each trial has probability $R(z)/W$ of accepting and returning $y+Bz$. Trials use independent randomness with the same deterministic preparation. The probability of first accepting at trial $s$ and returning this point is
\[
                     (1-\alpha)^{s-1}R(z)/W .
\]
Summing the geometric series gives $R(z)/Z=\pi_b(y+Bz)$. The mean trial count is $1/\alpha\le C$. Within each trial the label and comparison procedures stop almost surely. A countable union of their exceptional null events still has probability zero.

The argument works with any one of several tied modes fixed in preparation. Ties in the mass comparison used to select the mode are settled by exact arithmetic. A tie with the random continuous threshold is a different event and has probability zero.

\topic{Cost of an executed round}
The event that the algorithm executes round $p$ is $\{D\ge p\}$. For the first round this is certain. For each subsequent round use the previous round's ambiguity bound:
\[
        \Pr(D\ge p\mid j,t)
            \le\min(1,C_D2^{-(p-1)}).
\]
Using $\Pr(D>p)$ in its place could omit an expensive last round.

The corner coordinates require shifts and additions of the block bases and prefixes, with $O(L+\log(K+2))$-bit integers. The threshold interval uses $O(p)$ bits. The zero-pattern test and comparisons after division by $m$ cost at most $\soft(L+p+K+1)$. Two calls to Proposition~\ref{cert} dominate this bound up to a polynomial factor.

Thus every execution of round $p$ costs at most
\[
             c v^a(L+v)\log^b(2+L+v)
\]
for fixed nonnegative integers $a,b$, a constant $c$ and $v=p+K+2$. This worst-case bound at a given depth and block remains valid after conditioning on the complete history of the surviving prefixes.

\topic{Summing over two indices}
For $L,v\ge1$ we have
\[
 \begin{aligned}
 L+v&\le L(1+v),\\
 \log(2+L+v)&\le \log(2+L)+\log(1+v).
 \end{aligned}
\]
Increasing a fixed polynomial exponent therefore bounds each round by
\[
           c'L\log^b(2+L)(1+p+K)^{a'} .
\]
Conditional on $j,t$ the sum over depths, after removing the prefactor, is at most
\[
 \begin{aligned}
 &\sum_{p\ge1}(1+p+K)^{a'}\min(1,C_D2^{1-p})\\
 &\quad\le C_D(1+K)^{a'}
                   \sum_{p\ge1}(1+p)^{a'}2^{1-p}.
 \end{aligned}
\]
The final series converges by the ratio test. Equation~\eqref{Ktail} bounds the expectation of the remaining factor $(1+K)^{a'}$. Nonnegative summands justify the exchanges of sums and expectations before integrability is known.

This gives expected $\soft(L)$ time per trial for decisions. The same argument with the label tail and $O(L+p)$-bit operands gives $\soft(L)$ for the initial choice. Block generation costs bounded expected time in addition.

\topic{Completing the successful address}
Under label $j$ all residue strings together require
\[
               \sum_i\log_2 n_{ji}=\log_2 V_j
\]
bits when fully specified. By \eqref{address} this is at most $H+\log_2 C_1$ for every possible successful label. This pointwise bound does not assume that successful labels retain their initial probabilities.

Assemble each residue by storing its prefix and appending the missing suffix as a binary string. This need not shift a growing integer once per bit. The block base is another shift, by $\log_2 n_{ji}$, and the two disjoint parts of the coordinate can be concatenated.

Finally compute $y+BU_j k$ and restore the forced zeros. There are fixedly many products by fixed integers and additions on numbers of $O(L+\log(K+2))$ bits. All returned coordinates are at most $N$. This costs $\soft(L+K+1)$ even if a full address is charged on every trial for the purpose of estimating time only.

\topic{A renewal calculation}
Let $T_i$ denote a nonnegative cost of the $i$th trial in an infinite independent sequence of potential trials. Write $\tau$ for the first success. The event $\tau\ge i$ depends on the first $i-1$ trials and is independent of $T_i$. Thus
\[
 \begin{aligned}
   \E\sum_{i=1}^\tau T_i
    &=\sum_{i\ge1}\E[{\bf1}_{\{\tau\ge i\}}T_i]\\
    &=\sum_{i\ge1}(1-\alpha)^{i-1}\E T_1\\
    &=\E T_1/\alpha .
 \end{aligned}
\]
No independence between a trial's own cost and its success is used. For instance, a slow test could accept more often than a fast one.

Apply this formula to the total time including completion on success. Since $1/\alpha$ is bounded, the result is $\soft(L)$. Add the deterministic work in Propositions~\ref{prepare} and \ref{widths}. This proves Theorem A for nonempty positive-dimensional faces.

\topic{The additive bit bound}
Apply the renewal formula again, now only to the bits read in selecting the label, drawing the block and deciding the trial. Their expected number is bounded by a constant per trial, hence also by a constant over all retries.

Only the successful trial calls for reading any bits left after the decision. Adding its pointwise bound gives
\[
                        \E\mathcal B\le H+O_{A,w}(1).
\]
This upper estimate counts the already inspected prefix once in decision bits and possibly again in the bound for the whole successful address. The expected overcount is bounded by the decision cost. Charging complete addresses on failures instead could give a leading term $H/\alpha$, which in general cannot be absorbed in $H+O(1)$.

\topic{The entropy lower bound}
For fixed input unfold the deterministic computation between successive bit reads into a binary decision tree. Leaves are finite stopping strings. They form a prefix-free set and each leaf $s$ is reached with probability $2^{-|s|}$. Almost sure termination gives a total leaf probability of one. The entropy of the leaf equals
\[
                   \sum_s 2^{-|s|}|s|=\E\mathcal B.
\]
The output is a deterministic function of the leaf. Explicitly, let $p_x$ be the sum of the leaf probabilities returning $x$. Every such leaf satisfies $2^{-|s|}\le p_x$, hence $|s|\ge-\log_2 p_x$. Multiplying by each leaf probability and summing proves $\E\mathcal B\ge H$.

\topic{Empty and degenerate inputs}
If preparation returns an empty list there is no random experiment and no entropy assertion. A zero total or a zero-dimensional real face is resolved deterministically. In either nonempty case $H=0$ and the algorithm spends no random bits.

An integer singleton can also lie in a positive-dimensional real polytope. For the three columns of the hole example in Chapter~\ref{modes}, with new data $(1,2)$, the only integer table chooses the middle column. The rational point $(1/3,0,2/3)$ is a different real representation. Here $Z=1$ and \eqref{boxmass} bounds every address volume by a constant. No recognition of this special case is required to obtain bounded expected random cost.

This completes both Theorems A and B. The following construction uses the explicit mass comparison to control acceptance more finely.

\topic{Bit ledger for the numerical trial}
Order the labels so the sector spanned by $(1,-1),(1,0)$ comes first. Its interval is $[0,8/33)$. The first two label digits $00$ leave the range $[0,1/4)$, which crosses the boundary $8/33$. A third zero gives $[0,1/8)$ and determines the label. The two geometric indices are both zero when the next two requested index digits are zeros.

For the acceptance transcript of \see{reject} the bit counts are then as follows.
\[
 \begin{array}{lr}
 \text{Label selection}&3\\
 \text{Two block indices}&2\\
 \text{Threshold prefix}&9\\
 \text{Diagonal prefix}&9\\
 \text{Horizontal prefix}&6\\
 \text{Suffix at acceptance}&1\\ \hline
 \text{Total in this trial}&30
 \end{array}
\]
The full sixteen address digits appear exactly once in this ledger. They are divided between decision and completion. On the rejection transcript with the same label and block digits the ledger instead gives $3+2+2+2+2=11$ bits. That trial contributes no suffix to any future successful address.

If the final diagonal digit on acceptance is zero, the upper left counts become
\[
                   (258,253,0).
\]
If it is one, the counts are $(259,252,0)$. In both cases their sum is $511$. For the first outcome the reconstructed tables are
\[
 \begin{pmatrix}258&252\\252&258\end{pmatrix},\quad
 \begin{pmatrix}253&257\\257&253\end{pmatrix},\quad
 \begin{pmatrix}0&2\\2&0\end{pmatrix}.
\]
The aggregate entries are all $511$. The last layer lies on its support boundary even though the accepted cone coordinates are both strictly positive. A face of the feasible polytope and a face of a cone based at the mode convey different information.

The thirty bits are the cost of one specified accepting transcript. They do not estimate the average cost over retries. For these widths the finite sum at the end of \see{scales} gives $Z\approx21.2184$. With $W=1{,}081{,}344$, the mean number of trials per output is $W/Z\approx50{,}963$.

\topic{A second view of the entropy scale}
The same envelopes give a useful check on the order of $H$. Define two laws on labeled tuples,
\[
       P(j,k)=\frac{R_j(k)}{m(U_jk)Z},\qquad
       Q(j,k)=\frac{2^{-K}}{W}.
\]
The first chooses an output then splits its mass evenly over its labels. The second is the original proposal. On each point of positive $P$,
\[
               \frac{P(j,k)}{Q(j,k)}
                    =\frac WZ f_j(k)\le C .
\]
The output is a function of the label and tuple, so its entropy is no larger than that of $P$. For completeness, the cross-entropy bound follows by applying $\log x\le x-1$ to $Q/P$ on the support of $P$. Summing with weights $P$ yields
\[
     \sum_{P>0}P\log(Q/P)
             \le\sum_{P>0} Q-1\le0 .
\]
The support is finite here because the target fiber and the label set are finite. Dividing by $\log2$ gives
\[
 \begin{aligned}
           H&\le H(P)\le\E_P[-\log_2 Q(j,k)]\\
            &=\log_2 W+\E_P K\\
            &\le\log_2 Z+\log_2 C+Cd .
 \end{aligned}
\]
The last line uses $\E_P K\le C\E_Q K=Cd$. Together with $H\ge\log_2 Z$ this proves that min-entropy and Shannon entropy differ by a model constant throughout the family.

This auxiliary bound is independent of the prefix accounting. It would still hold for an implementation that completed every rejected address and therefore consumed too many bits. The stopping proof is what makes the entropy scale attainable while generating the output.

\topic{Reading the strip asymptotics}
For the balanced layers $(h,h,1)$, the direct sum in \see{scales} gave $Z$ comparable to $\sqrt h$. We can now deduce
\[
                       H=\tfrac12\log_2 h+O(1).
\]
The support itself contains $2h+1$ points on its central diagonal and $2h$ on each of its two neighbors, for a total of $6h+1$. Its uniform address length would be $\log_2 h+O(1)$, about twice the leading entropy cost.

There is another distinction from support length. In the small transverse direction the two off-center values have positive probability. Treating the support as a single diagonal would lose that mass even as $h$ increases. For $|k|\le\sqrt h/4$ and sufficiently large $h$ both $F_h(k)$ and $F_h(k+1)$ are bounded below by a positive constant using the earlier loss estimate. Hence the side sum is itself of order $\sqrt h$. The probability that the third layer differs from its center stays bounded away from zero. The bounded entropy overhead thus coexists with a transverse choice that cannot simply be discarded.

\ch{Raising acceptance}{Raising the acceptance probability}{refine}
The basic algorithm pays for simplicity with a conservative acceptance constant. We now approximate the labeled target more closely by a finite family of rectangles and a residual infinite tail. The purpose is to raise the probability of accepting one actual proposal. The price is extra preparation and a larger choice of components.

\topic{The hypotheses of Theorem D}
We assume a known upper bound $C$ with $W\le CZ$ and the dyadic corner guarantee of Proposition~\ref{cert}. These are the two quantitative inputs to the refinement. For the particular widths of \see{scales} we can use $C=2^dJC_1$. The rational construction of \see{arith} supplies the second input. Other envelopes must supply their own bounds before the conclusion can be transferred.

Fix $0<\varepsilon<1$. A fixed dyadic number no larger than $\varepsilon$ may be used for choosing constants. Thus no computation with a freely specified real number is required. All statements about input length hold at fixed refinement parameters.

Return to the labeled space $(j,k)$. Use
\[
   e=2^{-K},\qquad f=f_j(k),\qquad
   ef=\frac{R_j(k)}{m(U_j k)} .
\]
Summing $ef$ over this space gives exactly $Z$. Approximating $R_j$ separately on all labels without dividing by the multiplicity would give excess mass at shared points even as the rectangles shrink to singletons.

\topic{A finite head}
Choose positive integers $b_0,r_0,P$ and put $\delta=2^{-P}$. The head consists of tuples with $t_i<b_0$ for every axis. For each head block divide all residues at depth $r_0$, stopping earlier for completed axes. The pieces $Q$ are integer rectangles of equal cardinality within a block. The number over all labels and head blocks is at most
\[
                         J b_0^d 2^{dr_0}.
\]
This quantity can be large, but it is independent of $L$. Even when an entire block is split into singletons, its volume in that case is at most $2^{dr_0}$.

In a rectangle with uncertain zero pattern set $u_Q=1$. Otherwise $f$ is maximized at the near corner by Lemma~\ref{monotone} and constancy of multiplicity. Enclose this maximum to width at most $\delta/2$ using Proposition~\ref{cert} and division by the known multiplicity. Round the upper endpoint up to the grid of spacing $\delta/2$ and clip at one. Every rectangle satisfies $\sup_Q f\le u_Q\le1$. For rectangles with resolved zero pattern the rounding rule also gives
\[
             \sup_Q f\le u_Q\le\sup_Q f+\delta.
\]
For an exactly zero upper bound remove the rectangle. Every retained height satisfies $u_Q\ge2^{-P-1}$. This floor on positive heights follows from rounding, even if the true maximum is far smaller.

\topic{The new envelope}
Use $e'=eu_Q$ on a retained head rectangle, zero on a removed rectangle and $e'=e$ on the tail. Let $W'$ be the sum of $e'$ over all labeled points. Then
\[
                       ef\le e'\le e,\qquad
                       Z\le W'\le W .
\]
To estimate the excess, first normalize the basic envelope by $W$. Fix a head block $(j,t)$ and average over its original uniform addresses. Let $A_Q$ denote the event that the selected rectangle has a resolved zero pattern. On $A_Q$ the excess $u_Q-f$ is at most $h_j(l)-h_j(h)+\delta$, where $l,h$ are the corners of $Q$. On $A_Q^c$ it is at most one. Lemma~\ref{osc} and the exceptional-box estimate give
\[
\begin{aligned}
 \E[(u_Q-f){\bf1}_{A_Q}\mid j,t]&\le d2^{-r_0}+\delta,\\
 \E[(u_Q-f){\bf1}_{A_Q^c}\mid j,t]&\le d2^{-r_0}.
\end{aligned}
\]

The basic probability that some $t_i\ge b_0$ is at most $d2^{-b_0}$ by the union bound. On that event the relative excess is at most one. Multiplying these estimates by $W$ gives
\begin{equation}\label{excess}
 0\le W'-Z\le W
      \left(d2^{-b_0}+2d2^{-r_0}+2^{-P}\right).
\end{equation}

Choose the three parameters so that each parenthesized summand is at most $\varepsilon/(3C)$. Then $W'\le(1+\varepsilon)Z$ and
\[
           \alpha'=\frac Z{W'}\ge\frac1{1+\varepsilon}
                                     \ge1-\varepsilon .
\]
This estimate concerns the modified proposal itself. We construct it directly next.

\topic{Sampling the finite mixture}
Each retained head component $(j,t,Q)$ has mass
\[
                          2^{-K}u_Q |Q|.
\]
For the tail use disjoint components indexed by the first axis $i$ with $t_i\ge b_0$, in a fixed order of the axes. All earlier axes have indices below $b_0$, and all later ones are unrestricted. Within a label the basic block indices are independent, so the component has mass
\[
             W_j(1-2^{-b_0})^{i-1}2^{-b_0}.
\]
Summing over $i$ gives $W_j(1-(1-2^{-b_0})^d)$, the total tail mass of that label.

Every component mass is a dyadic rational with denominator length bounded in terms of the fixed parameters. Clear denominators by a common binary shift. The resulting integer weights have $O_{\varepsilon,A,w}(L)$ bits. Choose a component by the cumulative interval method of \see{cost}. Its expected bit consumption depends on the number of components, which is independent of $L$.

On a head component start with the known address prefixes of $Q$ and make its suffixes a uniform product of free binary strings. On a tail component, for $h<i$ sample the finite law
\[
           \Pr(t_h=s\mid t_h<b_0)=
             \frac{2^{-s-1}}{1-2^{-b_0}}
                  \quad(0\le s<b_0).
\]
For $h=i$ take $b_0$ plus a fresh ordinary geometric variable. This follows by dividing $2^{-b_0-s-1}$ by $2^{-b_0}$. Later indices are ordinary geometric. Leave the residues uniform and initially unread.

\topic{Rejection on the new proposal}
The preceding choices give probability $e'/W'$ to each labeled point. In the head accept at threshold $f/u_Q$ and in the tail at threshold $f$. In either case the accepted mass is
\[
                    \frac{ef}{W'}=\frac{R_j(k)}{m(U_jk)W'} .
\]
A removed rectangle has $f=0$ everywhere and makes no contribution. Adding all labels and retrying on failure therefore gives the exact target. A rejected point requires a new component choice. Redrawing inside the same rectangle until success would alter the component probabilities.

\lead{A small example}
Suppose two equally large rectangles in the same block have constant thresholds $1/2$ and $1/8$ and are assigned exactly those heights. Their new selection masses are in ratio four to one, and both always accept. Keeping the two rectangles equally probable and applying the new acceptance thresholds would lose the factor four. The update of the proposal weights is as necessary as the update of the test.

\topic{Small heights and precision}
Consider a retained head component. Its first $r_0$ prefix positions on each axis are fixed or the axis is already complete. At the next $p$ rounds the free suffixes are revealed as before. At relative depth $p$ the resulting boxes are precisely the ordinary depth $r_0+p$ partition restricted to this component.

The denominator $u_Q$ may be small. To make the error in $f/u_Q$ at most $2^{-p-4}$, request absolute width at most
\[
                        2^{-p-P-5}
\]
for the unscaled threshold. This uses precision argument $p+P+1$ in Proposition~\ref{cert}, independently of the prefix depth $r_0+p$. The positive height bound gives the required error after division. For example $u_Q=2^{-12}$ magnifies an absolute error by $4096$. Asking for twelve additional bits before division compensates exactly. The extra precision is fixed for a chosen refinement. If the zero pattern is unresolved, retain the safe interval $[0,1]$ for the scaled threshold independently of this request.

Every corner remains in its original block, so the multiplier for Proposition~\ref{cert} is still $2^K$. The new factor $1/u_Q$ is a rational division after the old enclosure. Thus the bit cost per head round is bounded by
\[
                \operatorname{poly}(p+P+K+1)
                         \,\soft(L+p+P+K+1).
\]

\topic{Averaging after the mixture changes}
For a subbox $B$ of a retained component write $a(B)$ for the drop of $h_j$ between its two corners if the multiplicity is resolved, and one otherwise. Its exact threshold oscillation after scaling is at most $a(B)/u_Q$. This bound also covers the use of $[0,1]$ on exceptional subboxes because $u_Q\le1$.

When forming the unconditional probability of a continued trial, the oscillation contribution of $Q$ is at most
\[
   \frac{e u_Q|Q|}{W'}
       \frac1{|Q|}\sum_{k\in Q}\frac{a(B(k))}{u_Q}
       =\frac e{W'}\sum_{k\in Q}a(B(k)).
\]
The small height has canceled. Summing through the head, enlarging to include discarded rectangles with nonnegative costs, and applying the two depth estimates yields at most
\[
                      \frac{W}{W'}2d\,2^{-r_0-p}.
\]
The ratio $W/W'$ is bounded by $C$ because $W'\ge Z$. The independent threshold interval and the scaled enclosure errors add at most a constant times $2^{-p}$. This proves an $O(2^{-p})$ bound for the joint event of selecting a head component and needing more than $p$ rounds.

The bound just proved is unconditional over the selected head rectangle. We do not require it to hold with the same constant after conditioning on a rare rectangle. This is sufficient because all head block sums satisfy $K\le d(b_0-1)$.

\topic{Time and fair bits}
Head preparation uses at most $Jb_0^d2^{dr_0}$ calls at fixed precision and bounded block sums. Their cost is $\soft_{A,w,\varepsilon}(L)$ including the formation of component weights. On the head the exponential decision tail just proved is summable against the polynomial round costs. On the tail the original conditional tail bound holds for each label and block. Truncated geometric variables are bounded, and the translated geometric variable adds the fixed constant $b_0$ to a variable with all moments finite. Thus the argument of \see{cost} applies to the tail as well.

The expected number of bits for component selection, indices and decisions is bounded per trial. On success the number of missing address bits is still at most $\log_2 V_j$. The previously selected head prefixes only shorten the remaining strings. Applying the renewal calculation with $\alpha'$ and then \eqref{address} proves the two cost guarantees of Theorem D.

The constants in this argument can deteriorate quickly. The rectangle count contains $2^{dr_0}$ and the grid has precision $P+1$. The proof does not give quasi-linear dependence on $\log(1/\varepsilon)$ for a variable tolerance. It gives an exact sampler for each fixed choice, with a finite trade between preparation and the probability of rejection.

\ch{Statistical derivations}{Derivations for the statistical models}{models}
We verify the reductions used in \see{apps}. In each case we specify the types counted by the output, the rows of the integer matrix and the factors that disappear after conditioning. A bijective change of coordinates preserves the list of probabilities and therefore preserves entropy.

\topic{Exponential tilts}
If $X_i$ are independent Poisson counts with positive means $\lambda_i$, the joint probability at $x$ is
\[
                 \exp(-\sum_i\lambda_i)
                       \prod_i\frac{\lambda_i^{x_i}}{x_i!}.
\]
Conditioning on a nonempty fiber removes the prefactor. More generally suppose
\[
                    \log\lambda=\log w+A^\top\theta .
\]
Then $\lambda^x=w^x\exp(\theta^\top b)$ on the fiber. The last factor is constant and disappears as well. The fixed rational activities need only represent the law after removal of this tilt. We do not need a numerical value of an unknown nuisance parameter $\theta$.

The total row implies the same conclusion for multinomial data. In the multinomial mass $N!\prod_i p_i^{x_i}/x_i!$ the factor $N!$ is constant, and a common change of scale in all $p_i$ contributes only a constant power of that scale.

\topic{Grouped binary data}
Use two types per group, success and failure, in that order. For $s$ groups use a row of ones, the $s$ group indicators and the indicator of the success types. For two groups the explicit matrix is
\[
              \begin{pmatrix}
              1&1&1&1\\
              1&1&0&0\\
              0&0&1&1\\
              1&0&1&0
              \end{pmatrix}.
\]
The redundant total row is convenient for the uniform convention. Right-hand side $(N,c,N-c,r)$ gives the table
\[
                       (t,c-t,r-t,N-c-r+t).
\]
Its nonnegative range is $\max(0,r+c-N)\le t\le\min(r,c)$. With activities $(\omega,1,1,1)$, multiplying the factorial mass by $c!(N-c)!$ gives the formula of \see{apps}.

For independent Bernoulli observations within each group, success odds $\lambda_i$ contribute $\lambda_i^{t_i}(1+\lambda_i)^{-c_i}$ times the binomial coefficient. The denominator is fixed by the group sizes. Writing $\lambda_i=\lambda_0\omega_i$, the product of the $\lambda_0$ powers is $\lambda_0^r$. In particular a common logistic intercept cancels exactly.

\topic{The third group}
With $s=3$, the group rows give failures $c_i-t_i$ and the total-success row gives $t_3=r-t_1-t_2$. The allowed integer pairs obey
\[
             0\le t_i\le c_i\ (i=1,2),\qquad
             r-c_3\le t_1+t_2\le r .
\]
The integer kernel in success counts consists of vectors $(u,v,-u-v)$. The failures change by the negatives of these amounts. Its basis is integral without any parity condition, giving the six sectors used throughout the paper.

If $\omega_2=\omega_3=\omega$, summing over $t_2+t_3=s_*$ yields
\[
   \omega^{s_*}\sum_t\binom{c_2}t\binom{c_3}{s_*-t}
       =\omega^{s_*}\binom{c_2+c_3}{s_*}.
\]
The identity follows by taking a coefficient of $(1+z)^{c_2}(1+z)^{c_3}$. With different odds the generating polynomial has two distinct roots whenever both group sizes are positive, so it cannot be a single power of one linear factor. The direct joint sampler requires no merging identity.

\topic{All two-way margins}
For clarity in this chapter $K$ denotes the number of layers. Use types $(a,b,i)$ for $a,b\in\{0,1\}$ and $1\le i\le K$. Take the total row and incidence rows for each possible value of each pair
\[
                         (a,i),\quad(b,i),\quad(a,b).
\]
A row is one exactly on the types matching the given pair. The first two families specify the row and column sums within layer $i$. Denote its total by $n_i$, its first row sum by $r_i$ and first column sum by $c_i$. Then the sole possible table with upper left count $t_i$ is
\[
 \begin{pmatrix}
       t_i&r_i-t_i\\
       c_i-t_i&n_i-r_i-c_i+t_i
 \end{pmatrix}.
\]
Thus
\[
 l_i=\max(0,r_i+c_i-n_i)\le t_i
                  \le u_i=\min(r_i,c_i).
\]

Let $T$ be the prescribed aggregate upper left count. Summing the four entries across layers gives respectively
\[
 T,\quad \sum r_i-T,\quad \sum c_i-T,\quad
           \sum(n_i-r_i-c_i)+T .
\]
These must agree with the third family of margins. Conversely this agreement, consistency of the two totals in each layer and the single equation $\sum t_i=T$ suffice for all two-way constraints.

For the full input also check that the supplied total equals $\sum_i n_i$. The compressed data admit an integer table precisely when all intervals are nonempty and
\[
                       \sum l_i\le T\le\sum u_i.
\]
Indeed, begin at the lower bounds and place the remaining units into successive layers up to their capacities. This construction works because each layer permits every intermediate integer. The earlier example of a semigroup hole shows why this specialized simplification does not extend to every matrix.

\topic{Dimension and boundaries}
For a kernel displacement the first two margin families force the change within layer $i$ to be
\[
                      \begin{pmatrix}z_i&-z_i\\-z_i&z_i\end{pmatrix}.
\]
The aggregate family requires precisely $\sum z_i=0$. Thus without structural zeros the kernel dimension is $K-1$ and the integer kernel is generated freely by $e_i-e_K$ for $i<K$ in layer coordinates. Every change of the first $K-1$ entries determines an integral change of the last.

For $K=3$ take $t_i=a_i$ at the center of the balanced example. Subtracting these values gives precisely $(u,v,-u-v)$. If $a_3=0$, then $u+v=0$ identically and the residual dimension is one when both other layers are positive. If instead $T=\sum l_i$ every layer is at its lower endpoint. This forces a point even though the unreduced kernel still has dimension two.

\topic{The odds in each layer}
Write the four fixed weights as $w_{00i},w_{01i},w_{10i},w_{11i}$. Substitution of the four counts gives a constant
\[
             w_{01i}^{r_i}w_{10i}^{c_i}
                         w_{11i}^{n_i-r_i-c_i}
\]
times $\omega_i^{t_i}$, where
\[
                  \omega_i=\frac{w_{00i}w_{11i}}{w_{01i}w_{10i}}.
\]
The constant is defined even when one exponent is negative because all activities are positive. It need never be computed. Multiplying the remaining factorial expression by $c_i!(n_i-c_i)!$ yields
\[
          \omega_i^{t_i}\binom{c_i}{t_i}
                              \binom{n_i-c_i}{r_i-t_i}.
\]
For fixed $\sum t_i=T$, replacing $\omega_i$ by $z\omega_i$ for every $i$ multiplies all masses by $z^T$. This proves the cancellation used in the residual comparison.

\topic{Structural zeros and hierarchies}
A structural zero forbids a type regardless of the data. Delete that column and its activity. Inserting zero at the deleted position recovers the table and contributes a factor one to the factorial mass. A forced zero from the observed margins is removed later by Lemma~\ref{facelemma}. Both operations preserve the law under restoration.

For a finite product of category sets let $c$ range over allowed cells. For each designated set of coordinates $S$ and each pattern $u$ on it, include the row
\[
                       A_{(S,u),c}={\bf1}_{\{c_S=u\}} .
\]
Append the total row. The log mean of a hierarchical Poisson model with fixed offsets can be written
\[
            \log\lambda_c=\log w_c+\theta_0+
                          \sum_S\theta_{S,c_S}.
\]
This is exactly the tilt representation above. Conditioning on the indicated margins eliminates every displayed parameter except the fixed offsets. The design and allowed cells are held fixed as the observations vary.

\topic{Ranking counts}
Fix $k$ items and take one column for each allowed complete ranking $\sigma$. For every pair $a<b$ include a row indicating whether $a$ precedes $b$ in $\sigma$. Together with the total row these constraints record the electorate size and pairwise totals. A vector $x_\sigma$ gives the multiplicities of the rankings.

For independent ballots with probabilities proportional to
\[
           w_\sigma\exp\left(\sum_{a<b}
                    \theta_{ab} A_{(a,b),\sigma}\right)
\]
the multiplicity vector has multinomial mass. Holding the comparison totals fixed removes the exponential tilt. Hence the sampler returns exactly the conditional ranking counts. To return a sequence of individually ordered ballots would require an additional random permutation and a different output-length analysis.

\topic{A finite simulation test}
Suppose $X_0$ has the null conditional law given the observed margins. Generate $X_1,\ldots,X_M$ independently with the same law and set $s_i=S(X_i)$. For a test rejecting at large values define
\[
                 p_*=\frac{1+\#\{i\ge1:s_i\ge s_0\}}{M+1}.
\]
For each index $i$ let $r_i$ count all indices, including itself, with score at least $s_i$. Among any fixed list at most $k$ indices have $r_i\le k$, as is seen by ordering the scores decreasingly and giving a tie the last rank in its group. Conditional exchangeability implies
\[
           \Pr(p_*\le u\mid b)
             \le\frac{\floor{u(M+1)}}{M+1}\le u
                 \quad(0\le u\le1).
\]
This proof includes ties without injecting auxiliary randomness. It controls the rejection probability of the simulation test. The exact conditional tail sum for a specified observed score is a separate deterministic quantity.

\appendix
\small
\ch{Notation and routines}{Notation and auxiliary routines}{aux}
The following lists separate model data, values computed after reading the margins and variables redrawn on every trial. They also specify the precision conventions used when combining the routines.

\topic{Symbols by lifetime}
\begin{description}
\item[$A,w$] Fixed integer design with total row, and fixed positive rational activities.
\item[$I,B$] The possible real support is selected from the observed margins. The fixed matrix $B$ for that support maps $\Z^d$ onto the full kernel lattice. In the proximity argument $r$ denotes this dimension.
\item[$U_j,J$] The $J$ maximal cones have unimodular generator matrices $U_j$. In table coordinates their columns are $BU_je_i$.
\item[$m(z)$] Number of maximal cones containing $z$, obtained from a table indexed by $j$ and the positive coordinates of $k=U_j^{-1}z$. A bare $m$ in the dimension bounds is the original cell count.
\item[$a,y$] Real fit and selected integer mode. Only $y$ is required after preparation.
\item[$R,Z$] Mass relative to the mode and its sum. $Z$ is used only in the analysis.
\item[$s,n$] Preliminary scale and actual block width. There is one pair per oriented ray.
\item[$V_j,W$] Number of addresses per block in label $j$ and total mass of the labeled envelope.
\item[$t,K$] Tuple of geometric indices and its sum. In the statistical applications $K$ instead counts strata.
\item[$p,D$] Current decision depth and final number of rounds. The multiplier $D_0$ is deterministic.
\item[$H,\mathcal B$] Entropy of the final count vector in bits and number of independent fair bits requested.
\end{description}

\topic{Fixed data preparation}
The following operations may be performed separately for each possible face of the column polytope.
\begin{enumerate}
\item Store the active column indices, an independent row subsystem and the equations needed to verify consistency.
\item Compute the full kernel basis by integer diagonalization. Enumerate minimal dependent column supports, solve their one-dimensional dependencies and primitive-normalize to obtain the circuit radius.
\item Form the sign arrangement. Triangulate its faces in increasing dimension. Repeatedly subdivide a largest-index cone and every neighbor sharing the selected minimal face.
\item Collect primitive generators in table coordinates. Remove duplicates and any vector strictly above another in the conformal order to obtain the Graver list.
\item For each label and possible positive-coordinate set, count the maximal cones containing every indicated generator. Store the resulting multiplicity.
\item Set $G$ to the largest absolute entry of a table direction and choose $D_0,\eta$ as in \see{scales}. For a zero-dimensional face omit all directional data.
\end{enumerate}
These steps use no observations. The per-input multiplication of each direction by a random integer is still charged.

\topic{Integer interval choice}
For positive integer masses $w'_1,\ldots,w'_J$, let $s_j$ be cumulative sums with $s_0=0$. The following is a reusable version of the choice rule. Zero masses may be removed first.

\begin{enumerate}
\item Initialize $a=0$, $b=1$. If there is a single component return it.
\item Read a fair bit $\xi$ and replace $(a,b)$ by $(2a+\xi,2b)$.
\item Find the least $j$ for which $a s_J<b s_j$. Return $j$ if $(a+1)s_J\le b s_j$. Otherwise go back to step 2.
\end{enumerate}
The search condition ensures $b s_{j-1}\le a s_J$. The stopping test supplies the other containment inequality. No division of close real numbers is used.

\topic{Corner enclosure}
For a requested depth $p$, block tuple $t$ and corner $k$, a rational implementation of \see{arith} can be organized as follows.
\begin{enumerate}
\item Compute $K,v$ and the signed table. If any cell is negative return zero at both endpoints.
\item Partition directions at $M_i=B_*v^2$, placing equality on the short side. Compute $y'$ and the exact rational $P_s$.
\item For the other directions form $Q_i'$ and the rational series arguments. For each affected cell compute the combined signed change $H_h$.
\item Use $b_*=p+K+10$ and select $T$ by the inequality in the truncation proof. Sum the direction series, then add the signed corrections using the power-sum recurrence.
\item Project the log approximation onto $(-\infty,0]$. Set $E=0$ for $S\le-b_*$. Otherwise use the rational exponential polynomial.
\item Scale by $2^KP_s$. Add and subtract $2^{-p-9}$, round outwards at grid spacing $2^{-p-7}$ and intersect with $[0,1]$.
\end{enumerate}
When the remaining displacement is zero the scaled short product can be rounded directly. Address completion and the multiplicity factor are handled by the calling algorithm.

\raggedright
\ch{Reproduction}{Reproducing the finite checks}{repro}
The accompanying \texttt{anc/} directory contains \texttt{verify.py} and an \texttt{experiments} tree. Run
\begin{center}\texttt{python3 anc/verify.py}\end{center}
from the directory containing the manuscript. The driver copies the experiment files to a temporary directory and checks recomputed values against the archived JSON. It uses the Python standard library. Run without disabling assertions. Wall times, interpreter version and platform are excluded from equality checks.

\topic{One free coordinate}
The subdirectory \path{rank-two-sections10/10-assets} contains the rectangle program. It imports the finite-product and bit routines from \path{toric-arbitrary10/10-assets}. For each of eight inputs it tests depths $0,3,6,9$. The pseudorandom source is reset to seed $20261223$ for each run of 300 outputs. Equal settings can consequently yield identical bit sequences. These runs are not independent replications for statistical inference.

The saved record includes the trial count, histogram, number of stored rectangles, number of requested bits per output and separate elapsed times. The program also compares selected relative masses with binomial coefficients, including endpoints and a mode. There are 100 such comparisons across all settings. Timing in the text comes from the archived run. The program uses direct rational products even for distant endpoints.

\topic{Two free coordinates}
The residual calculation in \path{rank-two-sections10/09-assets} provides the first six inputs for \path{toric-cones10/09-assets}. The latter adds a symmetric case, a case with ties and a case with a zero layer. The cone program computes two-dimensional coordinates by determinants, sums all covering envelope values and compares normalized accepted mass with both the direct factorial law and the independent-layer calculation.

For the nine cases the generator also produces fifty outputs each and checks support membership. These 450 draws check execution only. The equality of laws is checked separately by rational arithmetic at every point.

\topic{Three free coordinates}
The program in \path{toric-cones-audit10/10-assets} uses the four-layer convention of \see{models}. Write $B(a)=(4a,2a,2a,1)$ and $E=(2,1,1,1)$. The inputs are as follows.
\begin{description}
\item[small] Four $B(1)$ layers, $T=4$.
\item[ties] Four $E$ layers, $T=2$.
\item[biased] Four triples $(6,3,3)$, with respective odds $1/100,1,7,100$ and $T=6$.
\item[face2] One $B(0)$ and three $B(1)$, $T=3$.
\item[face1] Two $B(0)$ and two $B(2)$, $T=4$.
\item[singleton] Four $B(1)$ layers, $T=0$.
\item[wide] Four $B(10)$ layers, $T=40$.
\end{description}

For each nonempty proper set of positive layers, arrange the positive and negative indices in increasing order. A monotone path in their rectangular product gives three transfers, each from a negative to a positive layer. These edges form a tree on four vertices. The first edge joins two vertices and each subsequent step adds one new vertex. Removing leaves in turn determines the flow uniquely in integers. A point lies in the cone when all three flows are nonnegative.

There are eight choices with one sign class of size one, giving one path each. Six choices split the layers two and two and give two paths each, for twenty total labels. Coverage follows by matching supplies and demands in order. A tie exhausts both and one may insert a zero transfer to advance one index at a time.

The saved records include the label coordinates and rational threshold at each point. The code compares factorial and binomial weights and tests the accepted mass after adding all labels. These checks concern the full-address kernel. The program does not claim to check the stopping-time proof on every binary stream.

\ch{The interval case}{The one-dimensional specialization}{interval}
If the reduced kernel has dimension one, choose a primitive generator $g$ and any feasible mode $y$. Every feasible integer point is $y+tg$ for an integer $t$ in
\[
 -\min_{g_i>0}\floor{y_i/g_i}
       \ \le t\le\
          \min_{g_i<0}\floor{y_i/|g_i|}.
\]
The two closed cones are the positive and negative rays. Their only common point is zero. The label probabilities reduce to $n_+/(n_++n_-)$ and $n_-/(n_++n_-)$. A nonzero tuple uses the ordinary geometric threshold and a zero tuple uses threshold $1/2$.

\topic{The central table}
For the hypergeometric law on $[l,h]$ with
\[
               l=\max(0,r+c-N),\qquad h=\min(r,c),
\]
the ratio at successive feasible points is
\[
       \frac{(r-t)(c-t)}{(t+1)(N-r-c+t+1)} .
\]
Subtracting its denominator from its numerator gives $(r+1)(c+1)-(N+2)(t+1)$. Thus a mode is the integer part of $(r+1)(c+1)/(N+2)$ clipped to the feasible interval. When the expression is integral its predecessor also ties if feasible. This recovers the special mode calculation without polynomial elimination.

The generator in the fixed R source snapshot \cite{Rsrc} distinguishes a short lower range treated by inversion from the H2PE branch. In the notation above it uses the comparison of the mode minus $l$ with ten after symmetry reductions. This implementation observation is tied to that snapshot. The historical article \cite{KS} supplies the reference for the method. Neither a floating-point acceptance comparison nor a hardware uniform draw is used in our mathematical bit accounting.

\topic{The rectangle experiment}
For the program of \see{checks} let $a$ be the smallest of the four counts at its mode. Choose the smallest binary power $v$ with $v^2\ge256(a+1)$. At setting $s$ use rectangles of width $\max(2,\floor{v/2^s})$ on each side through distance $16v$. Round their near-end relative masses upwards to multiples of $2^{-24}$. Beyond that distance keep geometric blocks of width $v$ beginning at height $2^{-16}$. The mode is represented separately.

This design avoids a duplicate central point. It also retains a minimum two-point width, whereas the general refinement permits every axis to finish. The empirical data therefore cannot establish an arbitrary prescribed acceptance probability for the prototype. The general result uses the labeled refinement and certified interval arithmetic proved in the main text.

\clearpage\phantomsection

\end{document}